\documentclass[11pt]{article}
\usepackage[a4paper,margin=24mm]{geometry}
\usepackage{lmodern,amsmath,amssymb,booktabs,longtable,array,calc}
\usepackage[hidelinks]{hyperref}
\providecommand{\tightlist}{\setlength{\itemsep}{0pt}\setlength{\parskip}{0pt}}
\title{The sharp bandwidth cost of a voltage zero in a periodic unit-charge pulse}
\author{Lin Tao\\Independent Researcher, Shanghai, China\\\href{mailto:teller.lin@outlook.com}{teller.lin@outlook.com}\\\href{https://orcid.org/0009-0004-1291-515X}{ORCID: 0009-0004-1291-515X}}
\date{Revised public manuscript (version 7)}
\begin{document}
\maketitle
\begin{abstract}
We minimize the weighted number of hole excitations generated by a periodic unit-winding phase whose voltage is nonnegative, has trigonometric degree at most \(N\), and vanishes at a specified drive phase. In the full voltage class the infimum is asymptotic to \((\log N)^2/(2N^4)\). In the narrower class of nonnegative-weight cosine notches it is asymptotic to \(1/(2N^2)\). We also resolve the logarithmic corrections and the common constant term in the cost scaled by \(N^4\). Both leading constants are sharp, and the upper bounds are realized asymptotically by admissible finite-degree waveforms with an exact zero. The lower bound uses a centered real lift of the phase and the dual norm of the truncated derivative evaluation, including the low modes lost in the linearization.
With two antipodal zeros the full-class minimum has leading
\(4(\log N)^2/N^4\), eight times the one-pin value at leading order.
Imposing half-period symmetry instead costs order \(N^{-2}\), with
leading coefficient one.
For a separation \(4/N\) the two pins have a coupled leading coefficient:
the true cost is asymptotic to \(\alpha(\log N)^2/(4N^4)\), where
\(\alpha\) is the first coordinate of a two-dimensional inverse Gram
matrix. A finite nonnegative voltage realizes this coefficient.

For all distinct separations with $Ns\to0$, the leading coefficient is 2, with a uniform two-parameter correction. The limit differs from imposing one repeated value constraint.

The sharp coefficient persists uniformly on the full scaled interval $0<c=Ns\le4$, with a constructive nonnegative waveform. The exact coincidence is still the one-pin problem, not the divided-slope limit.
\end{abstract}

\section{Introduction}
Quantized Lorentzian pulses can generate minimal electronic excitations \cite{KKL}. For a periodic unit-charge drive this is reflected by a degree-one analytic inner map, with a strictly positive Poisson-kernel voltage. A prescribed voltage zero conflicts with that exact zero-hole waveform. The question here is quantitative and has two independent constraints: finite trigonometric degree of the voltage and a pinned exact zero. The bandwidth restriction is not imposed on the exponential phase, and every negative Floquet sideband is included in the objective. The experimental leviton setting of Dubois et al. \cite{Dubois} and the comparison of periodic pulse shapes in Hofer and Flindt \cite{Hofer} provide physical context, not an experimental claim for our optimized waveforms. Degree-one quantitative half-harmonic rigidity is a known result \cite{DSW}; the present use of a centered phase retains the missing first harmonic and resolves the sharp coefficient under the independent zero constraint. In the related fixed-calibration problem \cite{calibrated}, a fixed first voltage harmonic $a\in(0,1)$ and a finite mean-square cap produce an exponentially small minimum of order $a^{2N+2}/((1-a^2)N)$. Here there is no fixed first harmonic: nonnegativity and exact pinned zeros force a different localization regime and a logarithmically corrected inverse-power cost. The two minimization problems have distinct admissible classes and neither result is a replacement of the other.
\section{Admissible classes and sharp limits}

Use \(z=e^{-i\theta}\), \(f=\sum f_k z^k\), normalized measure
\(d\mu=d\theta/(2\pi)\), and natural logarithms. Fix \[
U=e^{-i(\theta+g_N)},\quad V=1+g_N'\ge0,\quad V(\pi)=0,\quad
H=\sum_{j\ge1}j|U_{-j}|^2 .
\] Here \(g_N\) is real and periodic of trigonometric degree \(N\). Its
derivative has zero mean, so \(V_0=1\). The cutoff applies to \(V\) and
the periodic phase. All sidebands of \(U\) enter \(H\).

Let \(M_N\) be the infimum over these voltages and \(C_N\) the infimum
in the subclass \[
V=1-\sum_{k=1}^N p_k\cos k(\theta-\pi),\qquad p_k\ge0,\quad\sum p_k=1 .
\] The sharp limits are \[
\boxed{\displaystyle \lim_{N\to\infty} \frac{2N^4 M_N}{\log^2 N}=1,
\qquad \lim_{N\to\infty}2N^2 C_N=1.}
\] The lower bounds hold with errors independent of the voltage for
degree \textbf{at most} \(N\). The upper witnesses have degree
\textbf{exactly} \(N\) eventually. Thus both readings of the cutoff give
the same limits. No finite-\(N\) optimizer is identified.

Monotonicity supplies a small real phase after centering. A sharp
dual-norm estimate for the derivative functional accounts for all
centered modes, including the first mode invisible to the linearized
hole count.

\subsection{Exact Fourier identities}\label{exact-fourier-identities}

For \(D(f)=\sum |k||f_k|^2\) one has \[
D(f)=\iint\frac{|f(z)-f(w)|^2}{|z-w|^2}\,d\mu(z)d\mu(w).
\] Rotation kills the cross terms and the geometric sum for a single
mode gives \(|k|\). For \(B_a(z)=(z-a)/(1-\bar a z)\), \(|a|=r<1\), the
squared chord transforms by the product of the two boundary Jacobians.
Hence composition preserves \(D\). Also \[
\int\bar U i\partial_\theta U\,d\mu=\sum k|U_k|^2=1,
\qquad D(U)=1+2H .
\] The signed sum is the winding in this convention and survives disk
automorphisms. Thus \(H\) is invariant under precomposition and constant
output rotation. In particular \(U=z\) is clean. This is the periodic
sign convention for the one-sided excitation criterion of \cite{KKL}.

The voltage of \(B_a\) is \[
P_a=\frac{1-r^2}{|z-a|^2}=1+2\Re\sum_{k\ge1}\bar a^k z^k .
\] The quotient \(U/B_a\) has winding zero and admits a smooth periodic
real lift \(h\) with \(U/B_a=e^{-ih}\). Then \(h'=V-P_a\). With
\(q=h\circ B_a^{-1}\), \[
E_a:=\sum_{k\ge1}\frac{|V_k-\bar a^k|^2}{k}
=\tfrac12 D(h)=\tfrac12 D(q),\qquad
H=\sum_{k\ge2}(k-1)|(e^{-iq})_{-k}|^2\le E_a. \tag{1}
\] Indeed the centered map is \(ze^{-iq}\). The negative energy of
\(e^{-iq}\) equals half its \(D\) by zero winding, and the exponential
contracts real distances into chord distances. This upper estimate is
exact as an inequality, with no smallness condition.

\subsection{Uniform lower bound for the nonlinear
phase}\label{uniform-lower-bound-for-the-nonlinear-phase}

It suffices to prove the unrestricted bound for \(H\le \log^2 N/N^4\)
and the subclass bound for \(H\le N^{-2}\). Outside the respective
ranges the claimed lower estimates already hold. All subsequent
constants are uniform within those ranges.

\subsubsection{Centering and a uniform real
lift}\label{centering-and-a-uniform-real-lift}

The harmonic extension of \(U\) has an interior zero \(a\). Otherwise
division by its modulus gives a disk extension into the circle of a
nonzero-degree boundary map. Precompose by \(B_a^{-1}\), which takes
zero to \(a\), and rotate the output to obtain \(F\) with \(F_0=0\) and
\(F_1\ge0\). The mean assertion follows from the harmonic mean-value
property after conformal change of variables. No unique choice of zero
is required.

Since \(\|F\|_2^2=1\), \[
\sum_{|k|\ge2}(|k|-1)|F_k|^2=2H,\qquad |F_{-1}|^2\le H .
\] Thus \(1-F_1^2\le3H\), \(\|F-z\|_2^2=2(1-F_1)\le6H\), and
\(D(F-z)=2H+2(1-F_1)\le8H\). Zero holes would force \(F=z\) and
\(V=P_a>0\), impossible here.

Write \(F=ze^{-iq}\) absorbing the rotation into the lift. The angle of
\(B_a^{-1}\) is increasing in the same circle parameter. Hence
\(1+q'\ge0\). Set \(W(u)=|e^{-iu}-1|^2\) and let \(l,b\) be the minimum
and maximum of \(q\). Follow the circle forward from a maximum to a
minimum within one period. Since \(-q'\le1\), \[
\int_l^b W(u)\,du=\int_{\rm arc} W(q)(-q')\,d\theta
\le 2\pi\|F-z\|_2^2\le12\pi H.
\] For length \(d=b-l\), the integral is at least \(2d-4|\sin(d/2)|\) by
direct integration. This is bounded away from zero for \(d\ge1\) and
bounded below by \(c d^3\) for \(0\le d\le1\). At some point
\(W(q)\le6H\). After a single shift by \(2\pi\mathbb Z\) we obtain
\(\|q\|_\infty=O(H^{1/3})\) uniformly even if \(r\) approaches one.

\subsubsection{Remainder in the hole
norm}\label{remainder-in-the-hole-norm}

The frequency shift gives \(D(e^{-iq}-1)\le D(F-z)+\|F-z\|_2^2\). On the
small arc the inverse phase is uniformly Lipschitz, so the double
integral gives \(D(q)\le C H\). On the range of \(q\), the derivative of
\(R(u)=e^{-iu}-1+iu\) has modulus at most \(\|q\|_\infty\). Consequently
\(D(R(q))^{1/2}\le C H^{1/3}\sqrt H\). Applying the triangle inequality
to (1) and using \(q_{-k}=\bar q_k\) gives \[
E_a\le C H,\qquad
\left(\sum_{k\ge2}(k-1)|q_k|^2\right)^{1/2}
\le(1+C H^{1/3})\sqrt H . \tag{2}
\] The first estimate alone would lose the leading constant. The second
keeps the exact shift by one and makes no estimate of \(q_1\) beyond
\(|q_1|\le C\sqrt H\).

\subsubsection{Missing voltage modes and the location of the
zero}\label{missing-voltage-modes-and-the-location-of-the-zero}

In the full problem put \(L=\log N\). Since \(V_k=0\) for \(k>N\), (2)
implies \[
\sum_{k>N}\frac{r^{2k}}{k}\le C L^2/N^4 .
\] For \(0<r<1\) put \(s=-N\log r\). The first \(\lfloor N/L\rfloor\)
terms give at least \(cL^{-1}\exp[-2s(1+1/L)]\). Thus \[
2s(1+1/L)\ge4L-3\log L-O(1),\qquad
s\ge2L-\tfrac32\log L-O(1).
\] By monotonicity of \(\tanh\), evaluating at this lower endpoint gives
\[
\frac{1-r}{1+r}\ge(1-o(1))L/N,\qquad r^N\le C L^{3/2}/N^2 .
\] These bounds are immediate for \(r=0\) as well. For the symmetric
truncation \(P_{a,N}\), set \(d=|1+\bar a|\). The geometric series at
\(z=-1\) gives \[
\frac{|P_{a,N}(\pi)-P_a(\pi)|}{P_a(\pi)}
\le\frac{2r^{N+1}d}{1-r^2}=O(\sqrt L/N).
\] In particular \(P_{a,N}(\pi)\ge(1-o(1))L/N\) for every direction of
\(a\), since \(d\le1+r\). This relative estimate excludes a spurious
cancellation by the tail.

In the subclass, (2) gives \(\bar a=p_1/2+O(N^{-1})\) and
\(\bar a^2=-p_2/2+O(N^{-1})\). Squaring the first and comparing real
parts yields \(p_1^2/4+p_2/2=O(N^{-1})\). Hence \(r=O(N^{-1/2})\) and
\(P_{a,N}(\pi)=1+O(N^{-1/2})\). Both cases now have \(N(1-r)\gtrsim L\).

\subsubsection{Exact derivative constraint and its sharp
norm}\label{exact-derivative-constraint-and-its-sharp-norm}

Let \(S=N(N+1)/2\) and \(L_N f=\sum_{|j|\le N}(-ij)(-1)^j f_j\). As
\(h=q\circ B_a\) up to a constant, the full voltage constraint is
exactly \[
L_N h=V(\pi)-P_{a,N}(\pi)=-P_{a,N}(\pi).
\] For \(k\ge1\) set \(c_k=L_N(B_a^k)\). On analytic functions modulo
constants with squared norm \(\sum_{j\ge1}j|f_j|^2\), the squared dual
norm of \(L_N\) is \(\sum_{j=1}^N j=S\) by the orthonormal basis
\(z^j/\sqrt j\). Composition by \(B_a\) is a surjective isometry here by
the chord formula and the analytic inverse. Therefore \[
\sum_{k\ge1}\frac{|c_k|^2}{k}=S,\qquad
L_N h=2\Re\sum_{k\ge1}q_k c_k . \tag{3}
\] The second equality uses reality and continuity in the energy norm.
The factor two accounts for the two conjugate halves.

The absolute coefficient sum of \(B_a\) is \(r+(1-r^2)/(1-r)\le3\), and
its absolute first moment is \((1-r^2)/(1-r)^2\). Convolving \(k\) times
gives \(|c_k|\le 2k3^{k-1}/(1-r)\). Take
\(m=\lfloor\log L/(2\log 3)\rfloor\) for sufficiently large \(N\). By
(2), the terms through \(m\) in (3) contribute at most \[
C\sqrt H\,m3^m/(1-r)=o(\sqrt{S H})
\] uniformly, since \(m3^m/L=O(\log L/\sqrt L)\). For the rest, (3)
gives \(\sum_{k>m}|c_k|^2/(k-1)\le(1+1/m)S\). Cauchy--Schwarz and (2)
now give \[
|P_{a,N}(\pi)|\le 2(1+o(1))\sqrt{S H}.
\] Applying the unshifted norm directly to all of \(q\) would miss the
justification for dropping the first few modes.

Squaring and inserting the lower bounds on the truncated Poisson voltage
gives \(H\ge(1-o(1))L^2/(4SN^2)\) in the full class and
\(H\ge(1-o(1))/(4S)\) in the subclass. The initial thresholds remove the
small-cost restrictions.

\subsection{Explicit finite-bandwidth
witnesses}\label{explicit-finite-bandwidth-witnesses}

Let \(K(x)=S^{-1}\sum_{k=1}^N k\cos(kx)\). The subclass voltage
\(1-K(\theta-\pi)\) has mean one, is nonnegative, vanishes at \(\pi\),
and has nonzero top coefficient. At \(a=0\), (1) gives
\(H\le\sum_{k=1}^N k/(4S^2)=1/(4S)\).

For the full class take \(t=2L/N\), \(r=e^{-t}\), \(b=(1-r)/(1+r)\) and
\[
T=1+2\sum_{k=1}^N r^k\cos(k\theta),\qquad
R=P_r-T=2\Re\frac{(re^{i\theta})^{N+1}}{1-re^{i\theta}}.
\] In particular \[
A=T(\pi)=b-\frac{2(-r)^{N+1}}{1+r}\sim L/N,\qquad
V=T-AK(\theta-\pi).
\] This is the exact parity-dependent correction. Differentiating \[
g_N=2\sum_{k=1}^N\frac{r^k}{k}\sin(k\theta)
-\frac A S\sum_{k=1}^N\sin k(\theta-\pi)
\] gives \(V-1\). Thus winding, mean and zero are exact. The top cosine
coefficient multiplied by \(N^2\) is \(2-(-1)^N(2+o(1))L\), eventually
nonzero on either parity.

\textbf{Sign on the whole circle.} For \(|x|\le4\pi/N\), retaining
\(k\le\lfloor N/4\rfloor\) gives \[
1-K(x)\ge \frac{2x^2}{\pi^2 S}\sum_{k\le N/4} k^3\ge cN^2x^2 .
\] For \(4\pi/N\le|x|\le\pi\), multiplying the weighted geometric sum by
\(1-e^{ix}\) gives a sum of \(N\) unit terms and an endpoint of
magnitude \(N\). Hence \(|K|\le 2N/(S|1-e^{ix}|)\le2\pi/(N|x|)\le1/2\).
Use the identity \[
V(\pi+x)=P_r(\pi+x)-b+A(1-K(x))-[R(\pi+x)-R(\pi)].
\] The Poisson difference is nonnegative. On \(|x|\le1/N\),
\(R'(\pi)=0\) by evenness about the antipode. The denominator
\(1+re^{ix}\) has modulus at least one there, and the first two
derivatives of its reciprocal are bounded absolutely. The
numerator\textquotesingle s derivatives of orders \(j=0,1,2\) are
bounded by \((N+1)^j r^{N+1}\). Thus the bracket is at most
\(CN^2r^{N+1}x^2\) in magnitude, negligible against \(cAN^2x^2\) for
\(x\ne0\). At zero both vanish. Elsewhere the bracket is bounded by
\(4r^{N+1}/(1-r)=O(1/(NL))=o(A)\) while \(1-K\ge c\). This proves
positivity away from the prescribed zero for large \(N\).

\textbf{Cost.} Below and including \(N\), the positive Fourier
coefficients of \(V-P_r\) are \(-A(-1)^k k/(2S)\). Above \(N\) they are
\(-r^k\). Formula (1) gives \[
H\le \frac{A^2}{4S}+\sum_{k>N}\frac{r^{2k}}k
\le\frac{A^2}{4S}+\frac{r^{2N+2}}{(N+1)(1-r^2)}
= (1+o(1))\frac{L^2}{2N^4}.
\] The last tail is \(O(N^{-4}/L)\). Disjointness is used only for the
voltage error inside \(E_r\). No spectral truncation of the exponential
has been made.

\section{A refined expansion for the full
class}\label{a-refined-expansion-for-the-full-class}

Use \(z=e^{-i\theta}\), \(f=\sum f_k z^k\), \(d\mu=d\theta/(2\pi)\) and
natural logarithms. For \(U=e^{-i(\theta+g_N)}\), \(g_N\) real periodic
of degree at most \(N\), require \(V=1+g_N'\ge0\) and \(V(\pi)=0\). This
fixes mean one and unit winding. Write \(M_N\) for the infimum of
\(H=\sum_{j\ge1}j|U_{-j}|^2\). The bandwidth restriction leaves the
exponential\textquotesingle s entire sideband sum in the objective.

Let \(L=\log N\), \(\ell=\log L\), and let \(w>0\) solve
\(w+\log(w/2)=2L\). The two estimates proved in this section, with
constants independent of \(N\), are \[
\frac{w^2+w}{8}-C\ \le\ N^4 M_N\ \le\ \frac{w^2+w}{8}+C .
\] Consequently \[
\boxed{N^4M_N=\tfrac12L^2-\tfrac12 L\ell+\tfrac14 L
+\tfrac18(\ell^2+\ell)+O(1).} \tag{1}
\] The lower bound covers every admissible voltage, including ones with
extra zeros. The upper witness has degree exactly \(N\) and only the
prescribed zero for all sufficiently large \(N\). The result therefore
holds under either stricter requirement as well. Neither an exact
constant in the bounded remainder nor any finite-\(N\) optimizer is
asserted.

We use a dual inequality for the combined derivative and missing-mode
constraints. The delicate point is that the centered quadratic hole form
annihilates the first harmonic. The derivative has no general finite
norm in that seminorm unless the exceptional mode is removed or
controlled.

\subsection{Centering and the nonlinear
loss}\label{centering-and-the-nonlinear-loss}

Put \(D(f)=\sum |k||f_k|^2\). On real functions modulo constants use \[
E(f,g)=\Re\sum_{k\ge1}k f_k\overline{g_k},\qquad
E(f)=E(f,f)=D(f)/2,\qquad J(f)=\sum_{k\ge1}|f_k|^2.
\] For \(|a|=r<1\) let \(B_a(z)=(z-a)/(1-\bar a z)\) and \[
P_a=\frac{1-r^2}{|z-a|^2}=1+2\Re\sum_{k\ge1}\bar a^k z^k,
\qquad C_a f=f\circ B_a^{-1}.
\] The chord integral \(\iint |f(z)-f(y)|^2/|z-y|^2\,d\mu(z)d\mu(y)\)
equals \(D(f)\) by the geometric sum for each mode and rotation
orthogonality. Under \(B_a\) the squared chord acquires the factor
\(P_a(z)P_a(y)\), canceling the two Jacobians. Thus \(C_a\) preserves
\(D\) and the real inner product \(E\). Also
\(\int\bar U i\partial_\theta U\,d\mu=1\) gives \(D(U)=1+2H\).
Precomposition preserves winding and therefore \(H\).

Since \(i\partial_\theta B_a=P_a B_a\), take a real periodic lift
\(U=B_a e^{-ih}\) up to constant rotation. Then \(h'=V-P_a\) and
\(q=C_a h\) gives \[
H=\sum_{k\ge2}(k-1)|(e^{-iq})_{-k}|^2
\le E(q)=E(h)=\sum_{k\ge1}|V_k-\bar a^k|^2/k. \tag{2}
\] Indeed the transformed map is \(ze^{-iq}\). Zero winding of
\(e^{-iq}\) splits its \(D\) equally between signs, and the real
exponential contracts distances to chord distances. The upper estimate
needs no special choice of \(a\).

For the lower bound take \(H\le L^2/N^4\). Larger costs already satisfy
the desired inequality. The harmonic extension of \(U\) has a zero \(a\)
inside the disk, since otherwise normalization to modulus one would
extend the nonzero boundary degree across the disk. By conformal
invariance of harmonicity and the mean-value property, the rotated
transform \(F=ze^{-iq}\) satisfies \(F_0=0\). Choose the rotation so
that \(F_1\ge0\). Parseval and winding imply \[
\sum_{|k|\ge2}(|k|-1)|F_k|^2=2H,\quad |F_{-1}|^2\le H,
\quad 1-F_1^2\le3H.
\] In particular \(\|F-z\|_2^2=2(1-F_1)\le6H\) and
\(D(F-z)=2H+2(1-F_1)\le8H\).

The angular derivative of the transformed phase is nonnegative, hence
\(q'\ge-1\). For \(W(t)=|e^{-it}-1|^2\) integrate \(-q'W(q)\) on a
forward arc from a maximum to a minimum. With \(d_q=\max q-\min q\) this
gives \[
2d_q-4|\sin(d_q/2)|\le\int_{\min q}^{\max q} W(t)\,dt
\le 2\pi\|F-z\|_2^2 .
\] The first inequality follows by integrating the cosine. The second
uses the chain rule and \(-q'\le1\) even if the arc contains reversals.
The left side is positive away from zero and comparable to \(d_q^3\)
near zero. Choose a branch using a point where \(W(q)\le6H\). Then
\(\|q\|_\infty=O(H^{1/3})\) and \(\|q\|_2^2=O(H)\).

Shifting \(F-z\) by \(z^{-1}\) bounds \(D(e^{-iq}-1)\) by
\(D(F-z)+\|F-z\|_2^2\). The inverse argument on the small arc is
uniformly Lipschitz, yielding \(E(q)=O(H)\). For \(R(t)=e^{-it}-1+it\),
\(|R'|\le\|q\|_\infty\) on the range interval, so
\(D(R(q))^{1/2}=O(H^{5/6})\). Take the difference of weighted norms in
(2) and square. Reality gives \[
Q(q):=\sum_{k\ge2}(k-1)|q_k|^2=E(q)-J(q)
=H+O(H^{4/3}),\qquad |q_1|\le\tfrac12\|q\|_2^2=O(H). \tag{3}
\] The last estimate uses \(0=F_0=(e^{-iq})_{-1}\) and
\(|R(t)|\le t^2/2\). Uniformly, \(N^4 H^{4/3}\le L^{8/3}/N^{4/3}=o(1)\).
No pointwise approximation of \(U\) was substituted for the weighted
objective.

\subsection{Derivative norm, localization and conformal low
modes}\label{derivative-norm-localization-and-conformal-low-modes}

Set \(S=N(N+1)/2\), let \(P_{a,N}\) be the symmetric truncation, and
write \(A=P_{a,N}(\pi)\) and \(T_N(r)=\sum_{k>N}r^{2k}/k\). The
derivative at \(\pi\) of the symmetric truncation of a real phase \(f\)
is the functional \[
\mathcal L_N f=2\Re\sum_{k=1}^N(-ik)(-1)^k f_k
=E(f,d_N),\qquad d_N=4\sum_{k=1}^N\sin k(\theta-\pi).
\] Indeed \((d_N)_k=2i(-1)^k\) for \(1\le k\le N\). Its squared dual
norm in \(E\) is \textbf{exactly} \(4S\). Since \(\mathcal L_N h=-A\),
the forced band component is \(h_b=-A d_N/(4S)\). Define the mean-zero
tail by \(h_t'=-(P_a-P_{a,N})\). All remaining freedom is
\(u=h-h_b-h_t\), with \(u'\) of bandwidth \(N\) and \(u'(\pi)=0\).
Orthogonality gives \[
E(h)=B+T_N(r)+E(u),\qquad B=A^2/(4S). \tag{4}
\] The cross term vanishes because \(E(h_b,u)=-A u'(\pi)/(4S)\). This
computation uses both conjugate halves in derivative evaluation and only
the positive half in \(E\).

By (3) and the preceding \(E(q)=O(H)\), \(|A|\le CL/N\) and
\(T_N(r)\le CL^2/N^4\). The case \(a=0\) would give \(A=1\). For
\(s=-N\log r\) the first \(\lfloor N/L\rfloor\) absent modes give \[
T_N(r)\ge c L^{-1}e^{-2s(1+1/L)},\qquad
s\ge2L-\tfrac32\ell-O(1).
\] Thus \(1-r\gtrsim L/N\) and \(r^N\lesssim L^{3/2}/N^2\). With
\(d=|1+\bar a|\), summing the geometric tail at \(z=-1\) gives \[
|A-P_a(\pi)|/P_a(\pi)\le 2r^{N+1}d/(1-r^2)=O(\sqrt L/N).
\] Since \((1-r)/(1+r)\le P_a(\pi)=(1-r^2)/d^2\le CL/N\), we have
\(1-r\asymp L/N\), \(s\asymp L\) and \(d\ge c_0>0\). This separation
follows from the small-cost hypothesis alone. There is no assumption
that \(a\) is real.

For real \(f\) Parseval and the forward boundary Jacobian give the exact
identity \[
2J(C_a f)=\int f^2P_a\,d\mu-\left(\int fP_a\,d\mu\right)^2 .
\] Put \(p=C_a d_N\). On \(|z+1|\le c_0/2\) one has \(P_a\le CL/N\) and
\(\int d_N^2\,d\mu=8N\). Elsewhere \(|d_N|\le8/|1+z|\) by the geometric
sum, and \(P_a\) integrates to one. Therefore \(J(p)=O(L)\). In
particular this bounds the total mass of all low modes without a growing
cutoff.

For an explicit check of the derivative norm in the shifted form,
restrict the functional \(q\mapsto\mathcal L_N(C_a^{-1}q)=E(q,p)\) to
real phases without first harmonic, modulo constants. Its squared dual
norm in \(Q\) is \[
\sum_{k\ge2}\frac{k^2}{k-1}|p_k|^2
=4S-|p_1|^2+\sum_{k\ge2}\frac{k}{k-1}|p_k|^2
=4S+O(L). \tag{5}
\] Weighted Cauchy--Schwarz is sharp by taking coefficients proportional
to \(k p_k/(k-1)\) for \(k\ge2\). On the actual \(q\), the omitted
pairing is bounded by \(C H\sqrt L\) by (3). The relative squared-norm
error \(O(L/N^2)\) costs at most \(O(L^3/N^2)\) in the scaled band
energy. The first mode cannot be discarded by treating \(Q\) as a norm
on all phases.

\subsection{Adding the two costs without double
counting}\label{adding-the-two-costs-without-double-counting}

From \(\|h_t\|_2^2\le2T_N(r)/(N+1)\) and \(\|P_a\|_\infty\le CN/L\) we
get \(J(C_a h_t)\le CT_N(r)/L\). Set \(y=C_a(h_b+h_t)\), \(X=B+T_N(r)\).
Equations (4) and the low-mode bound imply \[
E(q,y)=E(y)=X,\qquad
J(y)\le C\left(\frac{A^2 L}{S^2}+\frac{T_N(r)}L\right)
\le C\left(\frac{L^3}{N^6}+\frac{T_N(r)}L\right). \tag{6}
\] The band and tail remain orthogonal in \(E\). There is no such
assumption for \(J\) or \(Q\).

Complete the square in each mode \(k\ge2\) against \(y\). This gives an
independent lower estimate \[
\begin{aligned}
Q(q)&\ge 2E(q,y)-2\Re(q_1\overline{y_1})
-\sum_{k\ge2}\frac{k^2}{k-1}|y_k|^2\\
&\ge X-2|q_1|\sqrt X-2J(y).
\end{aligned}
\] Here the dual sum is at most \(X+2J(y)\) by the identity behind (5).
Since \(X\le CH\), the exceptional pairing is \(O(H^{3/2})=o(N^{-4})\).
Equations (3) and (6) yield \[
H\ge B+(1-C/L)T_N(r)-o(N^{-4}). \tag{7}
\] An alternative proof of the absorption is as follows. write \(q=y+v\)
with \(v=C_a u\). On \(k\ge2\), \(|y_k+v_k|^2\le3|y_k|^2+(3/2)|v_k|^2\)
and \(\sum_{k\ge2}|v_k|^2\le E(u)/2\). Thus
\(J(q)\le O(H^2)+3J(y)+3E(u)/4\). This leaves \(E(u)/4\ge0\) in (4) and
proves (7) as well. Both approaches retain the relative \(O(1/L)\) loss
only on the tail.

\subsection{Uniform scalar lower
bound}\label{uniform-scalar-lower-bound}

The relative truncation estimate and \(P_a(\pi)\ge\tanh(s/(2N))\) imply
\[
N^4B\ge s^2/8-O(L^{5/2}/N+L^4/N^2).
\] For an independent tail check use \(b_s(x)=e^{-2sx}/x\), decreasing
on \(x\ge1\). The sum \(T_N(e^{-s/N})\) is its right Riemann sum from 1
to infinity with mesh \(1/N\). It lies below the integral by at most
\(e^{-2s}/N\). Integration by parts gives the integral as
\(e^{-2s}/(2s)\) minus \((2s)^{-1}\int_1^\infty e^{-2sx}x^{-2}\,dx\), a
subtraction at most \(e^{-2s}/(4s^2)\). Therefore \[
T_N(e^{-s/N})=\frac{e^{-2s}}{2s}(1+O(1/L))
\] uniformly for \(s\asymp L\).

Let \(G(s)=N^4e^{-2s}/(2s)\) and \(f(s)=s^2/8+(1-C_1/L)G(s)\) for a
sufficiently large fixed \(C_1\). Equation (7) gives
\(N^4H\ge f(s)-o(1)\). Before minimization \(G(s)\) can be of order
\(L^2\), so replacing the relative loss by an additive bounded error at
this step would be unjustified.

The scalar equation gives \(w\sim2L\), \(G(w)=w/8\) and
\(G'(w)=-w/4-1/8\). Thus \(f(w)=(w^2+w)/8+O(1)\) and \(f'(w)=O(1)\).
Since \(G''=G[(2+1/s)^2+1/s^2]>0\), eventually \(f''\ge1/4\) on \(s>0\).
Completing the supporting quadratic gives \(f(s)\ge f(w)-2f'(w)^2\).
This proves the uniform lower inequality. The selected width need not be
an exact stationary point.

\subsection{Actual upper pulse and the whole-circle sign
test}\label{actual-upper-pulse-and-the-whole-circle-sign-test}

Take the real comparison center \(r=e^{-w/N}\), hence \(r^N=w/(2N^2)\).
Write \[
T=P_{r,N},\qquad R=P_r-T=2\Re\frac{(re^{i\theta})^{N+1}}{1-re^{i\theta}},\quad
b=\frac{1-r}{1+r},\quad A=T(\pi)=b-\frac{2(-r)^{N+1}}{1+r}.
\] Use \(K(x)=S^{-1}\sum_{k=1}^N k\cos(kx)\) and the explicit choice \[
V=T-AK(\theta-\pi),\qquad
g_N=2\sum_{k=1}^N\frac{r^k}{k}\sin(k\theta)
-\frac A S\sum_{k=1}^N\sin k(\theta-\pi).
\] Then \(1+g_N'=V\), \(V_0=1\) and \(V(\pi)=0\). Also
\(A=w/(2N)+O(w/N^2+w^3/N^3)>0\) eventually. The top cosine coefficient
is \(w/N^2-(-1)^N2A/(N+1)\). It is positive for odd \(N\). For even
\(N\) the leading asymptotic alone is inconclusive, but \[
A=\tanh(w/(2N))+\frac{rw}{(1+r)N^2}
<\frac{w}{2N}+\frac{w}{2N^2}.
\] Thus the coefficient is strictly positive on both parities.

For \(|x|\le4\pi/N\), \[
1-K(x)\ge\frac{2x^2}{\pi^2S}\sum_{k\le\lfloor N/4\rfloor}k^3\ge cN^2x^2 .
\] This uses \(|kx|\le\pi\) on the retained terms and nonnegativity of
every omitted difference. For \(4\pi/N\le|x|\le\pi\), multiplying
\(\sum k e^{ikx}\) by \(1-e^{ix}\) leaves \(N\) unit terms and an
endpoint of modulus \(N\), so
\(|K|\le2N/(S|1-e^{ix}|)\le2\pi/(N|x|)\le1/2\). Consequently
\(1-K\ge c\min(N^2x^2,1)\) everywhere on the chosen period.

The exact decomposition is \[
V(\pi+x)=P_r(\pi+x)-b+A(1-K(x))-[R(\pi+x)-R(\pi)].
\] The Poisson difference is nonnegative. For \(|x|\le1/N\), the
reciprocal of \(1+re^{ix}\) and its first two derivatives are bounded
independently of \(N\), since the denominator has modulus at least one.
The numerator derivatives up to order two have modulus at most
\((N+1)^2 r^{N+1}\). Symmetry gives \(R'(\pi)=0\). Hence the bracket has
size at most \(CN^2r^{N+1}x^2\), smaller than \(cAN^2x^2\) for all
nonzero \(x\) there since \(r^{N+1}/A=O(1/N)\). On \(1/N\le|x|\le\pi\)
its size is at most \(4r^{N+1}/(1-r)=O(1/N)=o(A)\), whereas
\(1-K\ge c\). At \(x=0\) the expression vanishes exactly. This proves
strict positivity off the pin for all sufficiently large finite \(N\).

The trial factor can be used directly in (2) without being a zero of the
harmonic extension. The band error and tail give \[
N^4 H\le N^4\left(A^2/(4S)+T_N(r)\right)
= w^2/8+o(1)+(w/8)(1+O(1/L)).
\] Indeed the scaled band error is \(O(w^2/N+w^4/N^2)\) and \(w/L\) is
bounded. This proves the matching upper inequality.

\subsection{Expansion and closure}\label{expansion-and-closure}

Substituting \(2L-\ell+\ell/(2L)\) into \(s+\log(s/2)-2L\) leaves
\(O(\ell^2/L^2)\). Its derivative exceeds one, so \(w\) differs from
that approximation by at most the same order. In \(w^2+w\) the resulting
error is \(O(\ell^2/L)=o(1)\). The expansion is
\(4L^2-4L\ell+2L+\ell^2+\ell+o(1)\), verifying (1).

\section{The constant in the full-class
expansion}\label{the-constant-in-the-full-class-expansion}

Use \(z=e^{-i\theta}\), \(f=\sum f_k z^k\), normalized circle measure
\(d\mu\), and natural logarithms. Let \(M_N\) be the infimum of \[
H=\sum_{j\ge1}j|U_{-j}|^2,\qquad U=e^{-i(\theta+g_N)},\qquad
V=1+g_N'\ge0,\qquad V(\pi)=0
\] for real periodic trigonometric \(g_N\) of degree at most \(N\). Thus
\(V_0=1\). Put \(L=\log N\) and let \(w>0\) solve \(w+\log(w/2)=2L\).

\textbf{There is one limit for both parities.} In fact, \[
\boxed{\displaystyle N^4 M_N-\frac{w^2+w}{8}
=-\frac{3}{16}+O(1/w).} \tag{1}
\] The conclusion also holds with degree exactly \(N\) and with the pin
required to be the only zero modulo the period. No claim about a
finite-\(N\) optimizer is needed.

Two contributions survive. The next term in the missing voltage spectrum
gives \(-1/16\). The one-mode shift in the true Floquet sum gives
\(-1/8\). A key issue is whether the free band modes can exploit that
shift further. The centered missing tail has exponentially little mass
in its first \(c w\) modes, which makes the extra possible gain
\(O(1/w)\) in scaled units.

The constant calculation uses the centering and localization estimates
from the preceding section, but needs sharper control of the missing
tail in the centered coordinate.

\subsection{Reduction to a bounded width
interval}\label{reduction-to-a-bounded-width-interval}

Write \(B_a(z)=(z-a)/(1-\bar a z)\), \(r=|a|\), \(P_a=(1-r^2)/|z-a|^2\)
and \(C_a f=f\circ B_a^{-1}\). For a real phase use \[
E(f,g)=\Re\sum_{k\ge1} k f_k\overline{g_k},\quad E(f)=E(f,f),\quad
J(f)=\sum_{k\ge1}|f_k|^2,\quad Q=E-J .
\] The Dirichlet form \(E\) is preserved by \(C_a\). Up to constant
rotation, write \(U=B_a e^{-ih}\), \(h'=V-P_a\), \(q=C_a h\). The exact
identity is \[
H=\sum_{k\ge2}(k-1)|(e^{-iq})_{-k}|^2. \tag{2}
\] It follows from the invariance of \(\sum |k||U_k|^2=1+2H\) under disk
automorphisms and the transformed map \(ze^{-iq}\).

For the lower bound restrict to \(N^4 H\le (w^2+w)/8+1\). All other
costs satisfy the claimed lower inequality directly. This restriction
implies \(H\le L^2/N^4\) eventually. Choose \(a\) at a harmonic
extension zero of \(U\), so the centered map has mean zero. The
preceding estimates, uniform over such choices, are \[
E(q)=O(H),\quad |q_1|=O(H),\qquad H=Q(q)+O(H^{4/3}). \tag{3}
\] In particular the error multiplied by \(N^4\) is \(o(1/w)\). The
small first coefficient comes from \((e^{-iq})_{-1}=0\) after centering.
For clarity, rotation and Parseval give \(\|ze^{-iq}-z\|_2^2=O(H)\). The
monotonicity \(q'\ge-1\) bounds the oscillation by \(O(H^{1/3})\) by
integrating \(|e^{-iq}-1|^2(-q')\) from a maximum to a minimum. On the
resulting small branch the inverse phase is Lipschitz, giving
\(E(q)=O(H)\) from the shifted Dirichlet norm. The exponential remainder
has Lipschitz constant \(O(H^{1/3})\) there and pointwise modulus at
most \(q^2/2\). These are the two error bounds in (3).

Let \(S=N(N+1)/2\), \(P_{a,N}\) be the symmetric truncation, and
\(A=P_{a,N}(\pi)\). Split \[
h=h_b+h_t+u,\qquad h_b=-\frac A S\sum_{k=1}^N\sin k(\theta-\pi),
\qquad h_t'=-(P_a-P_{a,N}),\quad (h_t)_0=0.
\] Then \(u'\) is band limited with \(u'(\pi)=0\). Since
\(E(h_b,u)=-A u'(\pi)/(4S)\), disjointness of the tail gives \[
y=C_a(h_b+h_t),\quad E(q,y)=E(y)=X=B+T,\quad
B=\frac{A^2}{4S},\quad T=\sum_{k>N}\frac{r^{2k}}k. \tag{4}
\]

Here are the localization details relevant to the precision of (1). From
\(X\le CH\) one gets \(|A|\lesssim L/N\) and \(r>0\). Setting
\(s=-N\log r\), the first \(\lfloor N/L\rfloor\) missing terms force
\(s\ge2L-\tfrac32\log L-O(1)\). Hence \(1-r\gtrsim L/N\) and
\(r^N\lesssim L^{3/2}/N^2\). The geometric tail at the pin gives \[
|A-P_a(\pi)|/P_a(\pi)\le 2r^{N+1}|1+\bar a|/(1-r^2)=O(\sqrt L/N).
\] Using \(P_a(\pi)\ge(1-r)/(1+r)\) now yields \(s\asymp L\),
\(|1+\bar a|\ge c_0>0\) and \[
N^4 B\ge s^2/8-O(L^{5/2}/N+L^4/N^2). \tag{5}
\]

To see the width restriction, let \(G(s)=N^4 e^{-2s}/(2s)\). The
previous coarse inequality is \(N^4H\ge f(s)-o(1)\) with
\(f(s)=s^2/8+(1-C/L)G(s)\). It uses \(J(C_a h_t)\lesssim T/L\) from the
Poisson Jacobian and \(J(C_a h_b)\lesssim L^3/N^6\) from separation at
the pin. The dual inequality in the lower-bound calculation below also
gives this coarse estimate by bounding \(1/(k-1)\le1\) for \(k\ge2\). As
\(G(w)=w/8\), \(f(w)=(w^2+w)/8+O(1)\), \(f'(w)=O(1)\) and \(f''\ge1/4\).
The cost restriction and the supporting quadratic imply \[
|s-w|\le C_0. \tag{6}
\] The constant is independent of the pulse. All further expansions are
uniform on this fixed interval, where \(G(s)=O(w)\).

\subsection{Two distinct tail
calculations}\label{two-distinct-tail-calculations}

\subsubsection{Missing Dirichlet
energy}\label{missing-dirichlet-energy}

The sum \(T\) is the right Riemann sum with mesh \(1/N\) for
\(e^{-2sx}/x\) on \([1,\infty)\). Monotonicity bounds the discretization
error by \(e^{-2s}/N\). Two integrations by parts give \[
N^4 T=G(s)\left(1-\frac1{2s}+O(s^{-2}+s/N)\right)
=G(s)-\frac{G(s)}{2s}+O(1/w). \tag{7}
\] Indeed the integral remainder is
\(2(2s)^{-2}\int_1^\infty e^{-2sx}x^{-3}\,dx\). In particular the
correction at \(w\) is \(-1/16\).

\subsubsection{Centered variance of the missing
phase}\label{centered-variance-of-the-missing-phase}

Let \(p=C_a h_t\). Its positive coefficients are those of the analytic
function \(F\circ B_a^{-1}\) at strictly positive powers, where \[
F(z)=-i\sum_{k>N}\frac{\bar a^k z^k}{k},\qquad h_t=F+\overline F
\] on the circle. The constant of the composition is \(F(a)=-iT\). By
Parseval and the forward boundary Jacobian, \[
J(p)=\int |F|^2 P_a\,d\mu-|F(a)|^2
=\sum_{k,l>N}\frac{r^{2\max(k,l)}}{kl}-T^2. \tag{8}
\] For \(k\ge l\) the Poisson integral of \(z^k\bar z^l\) is
\(a^{k-l}\), which cancels the phase of \(\bar a^k a^l\). The formula is
independent of the center\textquotesingle s direction. There is no
factor two since only the analytic half enters \(J\).

Group pairs by \(\max(k,l)=N+j\) and put \(x=e^{-2s/N}\). There are
\(2j-1\) pairs. Replacing \(1/(kl)\) by \(1/N^2\) has relative error
bounded with respect to the replacement by \(2j/N\). Thus the double sum
is \[
\frac{e^{-2s}}{N^2}\frac{x(1+x)}{(1-x)^2}\big(1+O(1/s)\big)
=\frac{e^{-2s}}{2s^2}\big(1+O(1/s+s/N)\big).
\] Indeed \(\sum j(2j-1)x^j/\sum(2j-1)x^j=O((1-x)^{-1})\). Since
\(N^4 T^2=O(w^2/N^4)\), this proves \[
N^4 J(p)=G(s)/s+O(1/w). \tag{9}
\] At \(s=w\) the shift therefore subtracts \(1/8\).

\subsubsection{Very little mass at low centered
modes}\label{very-little-mass-at-low-centered-modes}

For \(|\zeta|\le1/2\),
\(|B_a^{-1}(\zeta)|\le(r+1/2)/(1+r/2)\le1-(1-r)/3\). Since
\(1-r\ge s/(2N)\) eventually, the Taylor series above gives \[
\sup_{|\zeta|\le1/2}|F(B_a^{-1}(\zeta))|
\le C\frac{e^{-s-s/6}}{s}.
\] Here one sums a geometric majorant with ratio \(r(1-(1-r)/3)\) and
uses \(k>N\). Cauchy\textquotesingle s coefficient estimate now gives,
for \(m=\lfloor s/20\rfloor\), \[
N^4\sum_{k=1}^{m}|p_k|^2
\le C N^4 4^m e^{-2s-s/3}/s^2=O(e^{-c s})
\] by (6) and \(N^4e^{-2w}=w^2/4\). Above \(m\) one has
\(1/(k-1)\le1/m\). Together with (9), \[
N^4\sum_{k\ge2}\frac{|p_k|^2}{k-1}=O(1/w). \tag{10}
\] This estimate distinguishes the actual shift loss from the further
gain potentially available through free modes.

\subsection{Lower bound against all free band
modes}\label{lower-bound-against-all-free-band-modes}

For \(b_*=C_a h_b\) one has \(2J(b_*)\le\int |h_b|^2 P_a\,d\mu\). On
\(|z+1|\le c_0/2\) the weight is \(O(L/N)\) and
\(\|h_b\|_2^2=NA^2/(2S^2)\). Outside, the geometric sum gives
\(|h_b|\lesssim |A|/S\) and the weight integrates to one on the full
circle. Thus \(N^4J(b_*)=O(L^3/N^2)\). By Cauchy--Schwarz the cross term
with \(p\) in \(N^4 J(y)\) is \(O(L^{3/2}/N)=o(1/w)\). It follows from
(9)--(10) that \[
N^4J(y)=G(s)/s+O(1/w),\qquad
N^4\sum_{k\ge2}|y_k|^2/(k-1)=O(1/w).
\]

For each \(k\ge2\) complete the square with weights \(k-1\) against
\(k y_k\). Using (4), \[
\begin{aligned}
Q(q)&\ge 2X-2\Re(q_1\overline{y_1})-\sum_{k\ge2}\frac{k^2}{k-1}|y_k|^2,\\
\sum_{k\ge2}\frac{k^2}{k-1}|y_k|^2
&=X+J(y)-2|y_1|^2+\sum_{k\ge2}\frac{|y_k|^2}{k-1}.
\end{aligned}
\] The first-mode pairing has size \(O(H\sqrt X)=O(H^{3/2})\) by (3).
Dropping the favorable \(2|y_1|^2\) and applying (3), (5), (7) and
(9)--(10) yields \[
N^4 H\ge \Phi(s)-O(1/w),\qquad
\Phi(s)=\frac{s^2}{8}+G(s)\left(1-\frac{3}{2s}\right). \tag{11}
\] This argument does not require a free correction to be feasible. It
bounds any possible improvement over the forced cost, even allowing
additional freedom in the dual inequality.

The scalar displacement cannot change the constant. On (6),
\(G(s)\asymp w\), \(G'=-(2+1/s)G\) and \(G''=((2+1/s)^2+1/s^2)G\). Thus
\(\Phi''\ge c w\) eventually throughout that interval, while
\(\Phi'(w)=O(1)\) by \(G(w)=w/8\). The supporting quadratic at \(w\)
gives \(\Phi(s)\ge\Phi(w)-O(1/w)\). Finally \[
\Phi(w)=\frac{w^2+w}{8}-\frac{3}{16}.
\] This proves the lower half of (1) without assuming a minimizing
sequence has an exactly real center.

\subsection{Matching upper bound for the actual finite
pulse}\label{matching-upper-bound-for-the-actual-finite-pulse}

Use \(a=r=e^{-w/N}\) and \(K(x)=S^{-1}\sum_{k=1}^N k\cos(kx)\). Put \[
A=P_{r,N}(\pi)=\tanh(w/(2N))-\frac{2(-r)^{N+1}}{1+r},\qquad
V=P_{r,N}-A K(\theta-\pi).
\] A periodic primitive of \(V-1\) is
\(g_N=2\sum_{k=1}^N r^k\sin(k\theta)/k+h_b\). This fixes mean, winding
and the pin exactly. We have \(r^N=w/(2N^2)\),
\(A=w/(2N)+O(w/N^2+w^3/N^3)>0\) eventually, and \(N^4 B=w^2/8+o(1/w)\).
The top cosine coefficient is \(w/N^2-(-1)^N2A/(N+1)\). It is positive
on odd \(N\). For even \(N\), \[
A=\tanh(w/(2N))+\frac{r w}{(1+r)N^2}
<\frac{w}{2N}+\frac{w}{2N^2},
\] so the top coefficient is positive there too. The alternating
correction to \(A\) affects the scaled cost by \(O(w^2/N)\) at most.

\textbf{Sign check.} For \(|x|\le4\pi/N\), summing
\(1-\cos(kx)\ge2k^2x^2/\pi^2\) over \(k\le N/4\) with weights \(k/S\)
gives \(1-K(x)\ge cN^2x^2\). For \(4\pi/N\le|x|\le\pi\), summation by
parts gives \(|K(x)|\le 2N/(S|1-e^{ix}|)\le1/2\). Let
\(R=P_r-P_{r,N}=2\Re[(re^{i\theta})^{N+1}/(1-re^{i\theta})]\). Then \[
V(\pi+x)=P_r(\pi+x)-P_r(\pi)+A(1-K(x))-[R(\pi+x)-R(\pi)] .
\] The Poisson difference is nonnegative. On \(|x|\le1/N\),
\(R'(\pi)=0\) and \(|R''|\le CN^2r^{N+1}\) since \(|1+re^{ix}|\ge1\)
there. Thus the bracket is bounded by \(CN^2r^{N+1}x^2\), negligible
relative to the positive notch term off the pin. Elsewhere the bracket
is at most \(4r^{N+1}/(1-r)=O(1/N)=o(A)\). This proves strict positivity
off the pin for all sufficiently large finite \(N\).

\textbf{Actual sideband cost.} The inequality \(H\le E(h)\) alone would
miss \(-1/8\). The trial center need not be a harmonic zero. Instead
take \(h=h_b+h_t\) up to an irrelevant constant and \(q=y=C_r h\).
Direct summation gives \[
\|q\|_\infty\le N|A|/S+\frac{2r^{N+1}}{(N+1)(1-r)}
=O(w/N^2),\qquad E(q)=X=O(w^2/N^4).
\] The Lipschitz bound for \(e^{-it}-1+it\) on this interval and (2)
give \(|H-Q(q)|\le C\|q\|_\infty E(q)=O(w^3/N^6)\). This follows by
taking the difference of the two weighted norms, bounded by
\(C\|q\|_\infty\sqrt{E(q)}\), and multiplying by their sum. Hence \[
N^4H=N^4(B+T-J(y))+o(1/w)
=\frac{w^2+w}{8}-\frac1{16}-\frac18+O(1/w).
\] The tail and shift calculations apply directly at the chosen real
center since \(s=w\) and \(|1+r|\ge1\). This establishes the upper half
of (1) for each parity. The limiting constant refers to the specified
implicit \(w\) and the true nonlinear hole count.

\section{Scope}
The laws concern an idealized zero-temperature weighted hole count and the fixed class specified above. They do not identify a finite-degree optimizer or its uniqueness, give an error tolerance for the voltage zero, or impose a finite bandwidth on the scattering phase itself.

\section{Two antipodal zeros at unit winding}
With two antipodal zeros the full-class minimum has leading
\(4(\log N)^2/N^4\), eight times the one-pin value at leading order.
Imposing half-period symmetry instead costs order \(N^{-2}\), with
leading coefficient one.
For two prescribed antipodal pins, the exact full-class cost and the
infimum in the half-period subfamily obey
\[
 M_N^{(2)}=\frac{4(\log N)^2}{N^4}
 \left(1+O\!\left(\frac{\log\log N}{\log N}\right)\right),\qquad
 M_N^{(\pi)}\sim N^{-2}.
 \tag{Z.1}
\]
The trial in the full class has exactly the two requested zeros for all
sufficiently large \(N\), in both parities. The lower bound does not
assume symmetry and permits extra zeros. The optimum need not be
attained by any claimed finite-degree formula.
\subsection{Exact charge and uniform
reduction}\label{exact-charge-and-uniform-reduction}

Write \(D(f)=\sum |k||f_k|^2\). For real phases use \[
E(f,h)=\Re\sum_{k\ge1} k f_k\overline{h_k},\quad
E(f)=D(f)/2,\quad J(f)=\sum_{k\ge1}|f_k|^2,\quad Q(f)=E(f)-J(f).
\] Since \(\int\bar U i\partial_\theta U\,d\mu=1\), the positive
sideband count is \(1+H\) and \(D(U)=1+2H\). The clean mode is \(z\). We
report holes, without doubling the answer to count both members of an
excess pair.

For \(|a|=r<1\) put \[
B_a(z)=\frac{z-a}{1-\bar a z},\quad
P_a=\frac{1-r^2}{|z-a|^2}=1+2\Re\sum_{k\ge1}\bar a^k z^k,\quad
C_a f=f\circ B_a^{-1}.
\] The double integral of \(|f(z)-f(y)|^2/|z-y|^2\) against normalized
circle measures equals \(D(f)\) by Fourier orthogonality. Under a disk
automorphism the squared chord acquires the product of the two boundary
Jacobians, giving invariance of \(D\), hence of \(H\) at fixed winding.
Since \(i\partial_\theta B_a=P_a B_a\), write \(U=B_a e^{-ih}\) up to
constant phase, with \(h\) real periodic and \(h'=V-P_a\). For
\(q=C_a h\) the transformed map is \(ze^{-iq}\), so \[
H=\sum_{k\ge2}(k-1)|(e^{-iq})_{-k}|^2
\le E(q)=E(h)=\sum_{k\ge1}\frac{|V_k-\bar a^k|^2}{k}. \tag{Z.2}
\] Indeed \(e^{-iq}\) has zero winding and splits its \(D\) equally
between signs. The exponential contracts real distances to chord
distances. This upper bound holds for every comparison center.

For the lower bound choose a zero \(a\) of the harmonic extension of
\(U\). Such a zero exists by boundary degree, since otherwise
normalization would extend the circle map across the disk. Conformal
invariance of harmonicity makes \(F=ze^{-iq}\) have mean zero, and a
rotation makes \(F_1\ge0\). Uniformly as \(H\to0\), \[
E(q)\le CH,\qquad |q_1|\le CH,\qquad Q(q)=H+O(H^{4/3}). \tag{Z.3}
\] For completeness, Parseval gives \(\sum_{|k|\ge2}(|k|-1)|F_k|^2=2H\)
and \(|F_{-1}|^2\le H\). Hence \(1-F_1^2\le3H\) and
\(\|F-z\|_2^2+D(F-z)=O(H)\). Monotonicity of the phase implies
\(q'\ge-1\). Integrating \(|e^{-iq}-1|^2(-q')\) forward from a maximum
to a minimum bounds \(2d-4|\sin(d/2)|\) by \(2\pi\|F-z\|_2^2\), where
\(d\) is the oscillation of \(q\). Thus \(d=O(H^{1/3})\). Choosing the
branch at a point with chord error \(O(\sqrt H)\) gives
\(\|q\|_\infty=O(H^{1/3})\) and \(\|q\|_2^2=O(H)\). The inverse phase is
Lipschitz there, and \(D(e^{-iq}-1)\le D(F-z)+\|F-z\|_2^2\). This proves
the energy bound. The remainder \(e^{-iu}-1+iu\) has Lipschitz constant
\(O(H^{1/3})\) on the range and pointwise modulus at most \(u^2/2\).
Applying the first bound to the weighted norm in (Z.2) gives an error
\(O(H^{5/6})\) before squaring. Applying the second to
\((e^{-iq})_{-1}=0\) gives the first-mode estimate by reality. This
proves (Z.3) without cutting off the Floquet series.

\subsection{Lower bound for the entire two-pin
class}\label{lower-bound-for-the-entire-two-pin-class}

It suffices to consider \(H\le 8L^2/N^4\) for large \(N\). The rest
already satisfy the two-pin lower bound. As \(V_k=0\) above \(N\),
(Z.2)--(Z.3) imply \[
\sum_{k>N}\frac{r^{2k}}{k}\le CL^2/N^4 .
\] For \(r>0\) put \(s=-N\log r\). The first \(\lfloor N/L\rfloor\)
terms bound the left side below by \(cL^{-1}e^{-2s(1+1/L)}\). Therefore
\[
s\ge2L-\tfrac32\log L-O(1),\qquad
1-r\gtrsim L/N,\qquad r^N\lesssim L^{3/2}/N^2. \tag{Z.4}
\] The last two bounds also hold at \(r=0\).

\subsection{3.1 The averaged pin is
direction-sensitive}\label{the-averaged-pin-is-direction-sensitive}

Let \(P_{a,N}\) be the symmetric Fourier truncation,
\(m=\lfloor N/2\rfloor\) and \[
A=\tfrac12(P_{a,N}(0)+P_{a,N}(\pi)),\qquad
S_e=\sum_{1\le k\le N,\ k\ {\rm even}} k=m(m+1).
\] For either pin \(z=\pm1\) the relative truncation error is at most
\(2r^{N+1}|1-\bar a z|/(1-r^2)=O(\sqrt L/N)\) by the geometric series
and (Z.4). The average of the two \textbf{untruncated} values is \[
\frac{(1-r^2)(1+r^2)}{(1+r^2)^2-4(\Re a)^2}
\ge\frac{1-r^2}{1+r^2}.
\] Equality holds at a purely imaginary center. For \(r>0\) the last
ratio is \(\tanh(s/N)\). Using monotonicity at the lower endpoint of
(Z.4), and the trivial value one at \(r=0\), gives \[
A\ge \frac{2L}{N}\left(1-O(\log L/L)\right). \tag{Z.5}
\] The average is taken only in the constraint. No voltage, phase or
state has been symmetrized.

\subsection{3.2 Sharp evaluation in the centered hole
form}\label{sharp-evaluation-in-the-centered-hole-form}

Let \(\mathcal L_e\) be the average at \(0,\pi\) of the derivative of
the symmetric degree-\(N\) truncation. Then \(\mathcal L_e h=-A\)
exactly, and on real phases \[
\mathcal L_e f=E(f,d_e),\qquad
d_e=4\sum_{j=1}^m\sin(2j\theta),\qquad E(d_e)=4S_e .
\] Indeed the positive coefficients of \(d_e\) are \(2i\) on the
retained even modes and zero otherwise. Put \(p=C_a d_e\). Its energy
remains \(4S_e\). The boundary Jacobian and (Z.4) yield \[
J(p)\le\tfrac12\int d_e^2 P_a\,d\mu
\le4m\frac{1+r}{1-r}=O(N^2/L).
\] For all modes \(k\ge2\) the dual squared norm in \(Q\) is bounded by
\[
\sum_{k\ge2}\frac{k^2}{k-1}|p_k|^2
\le4S_e+2J(p)=4S_e(1+O(1/L)).
\] The missing first mode is controlled separately. From (Z.3) and the
centered pairing, \[
|A|=|E(q,p)|\le CH\sqrt{J(p)}
+\sqrt{Q(q)}\sqrt{4S_e+2J(p)}
\le 2\sqrt{S_e H}\,(1+O(1/L)).
\] Combining with (Z.5) proves \[
H\ge\frac{4L^2}{N^4}\left(1-O(\log L/L)\right). \tag{Z.6}
\] This argument allows arbitrary non-even harmonics in the voltage and
arbitrary center direction.

\subsection{A finite pulse with both values and both slopes
exact}\label{a-finite-pulse-with-both-values-and-both-slopes-exact}

Choose the center \(a=-ir\), \(r=e^{-t}\), \(t=2L/N\). The pulse peaks
at \(\theta=\pi/2\). Set \[
P=\frac{1-r^2}{1+r^2-2r\sin\theta},\qquad
T=1+2\sum_{k=1}^N r^k\cos k(\theta-\pi/2),\qquad R=P-T .
\] Reflection about \(\pi/2\) gives \(T(0)=T(\pi)=A\) and
\(T'(0)=-T'(\pi)=D_0\). Define the even-frequency notch and an odd
frequency by \[
K_e(\theta)=S_e^{-1}\sum_{j=1}^m 2j\cos(2j\theta),\qquad n=2m-1 .
\] Here \(n=N-1\) for even \(N\) and \(n=N-2\) for odd \(N\). Use the
polynomial \[
\boxed{V=T-A K_e(\theta)-\frac{D_0}{n}\sin(n\theta).} \tag{Z.7}
\] A real periodic primitive of \(V-1\) is \[
g_N=2\sum_{k=1}^N\frac{r^k}{k}\sin k(\theta-\pi/2)
-\frac A{S_e}\sum_{j=1}^m\sin(2j\theta)
+\frac{D_0}{n^2}\cos(n\theta).
\] The mean is exactly one. Since \(K_e\) has value one and derivative
zero at both pins, the odd sine in (Z.7) cancels the opposite slopes
without changing either value. Thus \(V=V'=0\) at each pin. The first
harmonic of \(T\) survives for large \(N\), so this pulse does not have
period \(\pi\).

For estimates use \[
R=2\Re\frac{(re^{i(\theta-\pi/2)})^{N+1}}{1-re^{i(\theta-\pi/2)}} .
\] Since \(r^N=N^{-2}\), \(\|R\|_\infty=O(1/(NL))=o(t)\). In fixed small
neighborhoods of the two pins the denominator stays bounded away from
zero, so \(|R^{(j)}|\le C N^{j-2}\) for \(0\le j\le2\). There
\(P,P',P''\) are \(O(t)\). In particular \[
A=\tanh t+O(N^{-2})\sim t,\qquad D_0=O(t).
\] For odd \(N\) the top harmonic of \(T\) is untouched. For even \(N\)
the cosine coefficient at \(N\) is \(2(-1)^{N/2}N^{-2}-AN/S_e\), nonzero
eventually since \(AN/S_e\sim8L/N^2\). This also checks exact degree for
the full-class witness.

\subsection{4.1 Positivity on the full
circle}\label{positivity-on-the-full-circle}

Let \(x=\operatorname{dist}(\theta,\pi\mathbb Z)\in[0,\pi/2]\).
Uniformly for large \(N\), \[
1-K_e(\theta)\ge c\min(N^2x^2,1),\qquad
|K_e(\theta)|\le C/(Nx)\quad(x>0). \tag{Z.8}
\] Indeed \(K_e\) is the normalized sum with weights \(j\) at argument
\(2x\). For \(2x\le4\pi/m\), retain \(j\le\lfloor m/4\rfloor\) and use
\(1-\cos(2jx)\ge 2(2jx)^2/\pi^2\). Otherwise the identity obtained by
multiplying \(\sum j e^{2ijx}\) by \(1-e^{2ix}\) gives modulus at most
\(2m\) for the product. After normalization this yields
\(|K_e|\le2\pi/(m\cdot 2x)\le1/2\) there, and the same reciprocal bound
holds for every \(x>0\).

Write \(V=A(1-K_e)+W\) where \(W=T-A-(D_0/n)\sin(n\theta)\). The
following three regions exhaust the circle.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \textbf{Within \(1/N\) of a pin.} Both \(W\) and \(W'\) vanish at the
  pin. The derivative estimates above give \(|W''|\le C(t+1+Nt)\). Hence
  \(|W|\le C(1+Nt)x^2=o(A N^2)x^2\). The first term in (Z.8) dominates
  for every \(0<x\le1/N\).
\item
  \textbf{From \(1/N\) to a fixed small \(\delta\).} In the fixed pin
  neighborhoods \(|T'|\le C(t+1/N)\le C' t\). Thus
  \(|W|\le C't\delta+C t/n\). First choose \(\delta>0\) sufficiently
  small using the constant in (Z.8) and \(A/t\to1\), then take \(N\)
  large. This is strictly less than \(cA\).
\item
  \textbf{At distance at least \(\delta\).} Globally
  \(P\ge(1-r)/(1+r)=\tanh(t/2)\sim t/2\). Each of \(\|R\|_\infty\),
  \(A C/(N\delta)\) and \(|D_0|/n\) is \(o(t)\). Thus (Z.7) is strictly
  positive there too.
\end{enumerate}

The intermediate region is needed because neither pin is a minimum of
the comparison Poisson voltage. The estimates prove exact nonnegativity
and exclude every other zero for sufficiently large finite \(N\).

\subsection{4.2 Cost of the actual
exponential}\label{cost-of-the-actual-exponential}

The three voltage discrepancies from \(P\) have disjoint Fourier
supports, namely the even band, the odd pair \(\pm n\), and the tail
above \(N\) in absolute frequency. Applying (Z.2) at this trial center
gives \[
H\le \frac{A^2}{4S_e}+\frac{D_0^2}{4n^3}
+\sum_{k>N}\frac{r^{2k}}{k}.
\] The first term equals \(4L^2/N^4\) times \(1+O(N^{-1}+t^2)\), since
\(S_e=N^2/4+O(N)\). The slope correction costs \(O(L^2/N^5)\). The last
term is bounded by \(r^{2N+2}/((N+1)(1-r^2))=O(N^{-4}/L)\). This matches
(Z.6). Disjointness was used only in the phase energy. All negative
sidebands of the true exponential remain in (Z.2).

\subsection{Why the periodic comparison
loses}\label{why-the-periodic-comparison-loses}

For a \(\pi\)-periodic voltage, \(g_N\) may be chosen \(\pi\)-periodic
since the integral of \(V-1\) over a half-period vanishes. Hence
\(U(\theta+\pi)=-U(\theta)\) and its mean is zero. One may center at
\(a=0\) in (Z.3), so \(A=1\), \(p=d_e\), \(p_1=0\), and \(J(p)=4m\). For
costs \(H\le 2/N^2\) the same dual estimate gives \[
1\le (4S_e+8m)(H+O(H^{4/3})),
\] which implies \(H\ge(1-o(1))/(4S_e)\). Larger costs satisfy the bound
directly. The admissible comparison \(V=1-K_e\) has only the two pins by
(Z.8), and (Z.2) at \(a=0\) gives \(H\le1/(4S_e)\). This proves the
second equivalent in (Z.1) for both parities with the degree cap.

\textbf{Conclusion.} The antipodal requirements permit a single off-pin
concentration while periodicity forces the harmonic center to be
available at zero. Their asymptotic costs differ in scale. The leading
full-class coefficient follows from the averaged pin bound and a finite,
slope-corrected pulse. No subleading coefficient is claimed.

\section{Coupled voltage zeros on the inverse-bandwidth scale}
Keep both required values \(V(0)=V(4/N)=0\).
Writing \(L=\log N\), \(v(t)=(\cos(2t),\,t\sin(2t))^T\),
\(G=\int_0^1 t\,v(t)v(t)^Tdt\), and
\((\alpha,\beta)^T=G^{-1}(1,0)^T\), the optimum is
\[
 M_N[4]=\frac{\alpha}{4}\frac{L^2}{N^4}
 \left[1+O\left(\frac{\log L}{L}\right)\right].
 \tag{C.1}
\]
Here \(\alpha/4\) is approximately \(2.41783\), so the ratio to one pin
tends to about \(4.83566\), not two. Positivity enforces both zero
slopes; after imposing these constraints the whole-circle inequality
imposes no further leading-order penalty for this separation.
\subsection{Centering and control of the true
cost}\label{centering-and-control-of-the-true-cost}

Rotate to \(u=\theta-2/N\) so the pins are \(u=\pm 2/N\). Rotation
changes no Fourier magnitudes. Use \(z=e^{-iu}\) in this coordinate. For
real phases put \[
E(f,h)=\Re\sum_{k\ge1}k f_k\overline{h_k},\quad E(f)=E(f,f),\quad
J(f)=\sum_{k\ge1}|f_k|^2,\quad Q(f)=E(f)-J(f).
\] For \(|a|=r<1\) put \(B_a(z)=(z-a)/(1-\bar a z)\),
\(P_a=(1-r^2)/|z-a|^2\), \(C_a f=f\circ B_a^{-1}\). Write
\(U=B_a e^{-ih}\) up to constant rotation, \(h'=V-P_a\), \(q=C_a h\).
Then \[
H=\sum_{k\ge2}(k-1)|(e^{-iq})_{-k}|^2
\le E(q)=E(h)=\sum_{k\ge1}|V_k-\bar a^k|^2/k . \tag{C.2}
\] Indeed \(D(f)=\sum |k||f_k|^2\) equals the double integral of the
squared chord quotient against normalized circle measures. The two
Jacobians cancel under a disk automorphism. Hence \(D\) and the real
form \(E=D/2\) are invariant. Winding gives \(D(U)=1+2H\). The
transformed map is \(ze^{-iq}\), and the zero-winding factor splits its
energy equally between signs. The exponential contracts chord distances
from real phase differences, proving (C.2) for any center.

For a lower bound choose a zero \(a\) of the harmonic extension of
\(U\), which exists by boundary degree. Rotate \(F=ze^{-iq}\) so
\(F_1\ge0\). Conformal invariance of harmonicity gives \(F_0=0\). The
uniform centering estimates from (Z.3) are \[
E(q)=O(H),\qquad |q_1|=O(H),\qquad Q(q)=H+O(H^{4/3}). \tag{C.3}
\] To recall the nonlinear control, \(\sum_{|k|\ge2}(|k|-1)|F_k|^2=2H\)
and \(|F_{-1}|^2\le H\) give \(\|F-z\|_2^2+D(F-z)=O(H)\). Monotonicity
gives \(-q'\le1\). Integrating \(|e^{-iq}-1|^2(-q')\) from a maximum to
a minimum along a forward arc bounds \(2d-4|\sin(d/2)|\) by
\(2\pi\|F-z\|_2^2\), where \(d\) is the oscillation. Choosing the branch
near zero at a point of small chord error gives
\(\|q\|_\infty=O(H^{1/3})\), \(\|q\|_2^2=O(H)\). The inverse phase is
Lipschitz on this arc, and shifting \(F-z\) by \(z^{-1}\) costs at most
the extra squared \(L^2\) norm in \(D\). Thus \(E(q)=O(H)\). The
exponential remainder has Lipschitz constant \(O(H^{1/3})\) on the arc
and modulus at most \(q^2/2\). The weighted norm in (C.2) therefore
differs from \(\sqrt{Q(q)}\) by \(O(H^{5/6})\), and \(F_0=0\) gives the
first-mode bound. This proves (C.3).

\subsection{Coupled lower bound without
symmetry}\label{coupled-lower-bound-without-symmetry}

Restrict to \(H\le 4L^2/N^4\) since larger costs already suffice. The
missing modes in (C.2) and (C.3) give
\(\sum_{k>N}r^{2k}/k\le CL^2/N^4\). For \(r>0\), retaining the first
\(\lfloor N/L\rfloor\) terms with \(s=-N\log r\) gives
\(cL^{-1}e^{-2s(1+1/L)}\le CL^2/N^4\). Consequently \[
s\ge2L-\tfrac32\log L-O(1),\quad 1-r\gtrsim L/N,\quad
r^N\lesssim L^{3/2}/N^2.
\] At \(r=0\) use \(s=+\infty\). In particular
\(P_a\ge(1-r)/(1+r)\ge (L/N)(1-O(\log L/L))\).

Let \(T=P_{a,N}\) be the symmetric degree-\(N\) truncation. Uniformly
around the circle, \[
|T-P_a|+N^{-1}|T'-P_a'|\le C(\sqrt L/N)P_a,
\qquad |P_a'|\le C(N/L)P_a. \tag{C.4}
\] Indeed with \(d=|1-\bar a z|\) the geometric tail
\(2\Re[(\bar a z)^{N+1}/(1-\bar a z)]\) bounds the left side by
\(Cr^{N+1}(d^{-1}+N^{-1}d^{-2})\). Divide by \((1-r^2)/d^2\) and use
\(d\le2\). The logarithmic derivative of \(P_a\) has modulus at most
\(2/d\).

For a voltage \(W\) write \[
\mathcal A W=\tfrac12[W(2/N)+W(-2/N)],\qquad
\mathcal B W=-\tfrac1{2N}[W'(2/N)-W'(-2/N)].
\] Both vanish for \(V\) since nonnegative smooth functions have zero
slope at a zero. On \(\cos(ku)\) their responses are \(v(k/N)\), and
both annihilate the sine. These two necessary combinations of the four
constraints suffice for the lower bound. In particular
\(A=\mathcal A T\ge (L/N)(1-O(\log L/L))\) and
\(|\mathcal B T|\le CA/L\) by (C.4).

Put \(\lambda=(\alpha,\beta)^T\), \(c_k=\lambda^Tv(k/N)\) for
\(1\le k\le N\), and \(d_N=4\sum_{k=1}^N c_k\sin(ku)\). With \(h_N\) the
symmetric truncation, \[
E(h,d_N)=(\alpha\mathcal A+\beta\mathcal B)h_N'
=-\alpha A-\beta\mathcal B T .
\] Moreover \[
G_N=N^{-2}\sum_{k=1}^N k v(k/N)v(k/N)^T=G+O(N^{-1}),\quad
E(d_N)=4N^2\lambda^TG_N\lambda=4N^2(\alpha+O(N^{-1})).
\] Here \(G\) is positive definite since the two analytic functions are
linearly independent. For \(p=C_a d_N\) the Jacobian gives
\(J(p)\le\tfrac12\int d_N^2P_a\,d\mu=O(N^2/L)\) since
\(\|d_N\|_2^2=O(N)\) and \(\|P_a\|_\infty=O(N/L)\). Now \[
\begin{aligned}
(\alpha-O(1/L))A &\le |E(q,p)|\\
&\le |q_1|\sqrt{J(p)}+\sqrt{Q(q)}\sqrt{E(p)+2J(p)}\\
&\le 2N\sqrt{\alpha H}\,(1+O(1/L)).
\end{aligned}
\] The second line uses \(k^2/(k-1)\le k+2\) for \(k\ge2\). The first
mode is controlled by (C.3). Squaring proves the lower side of (C.1),
uniformly in the center and in every discarded odd component of the
phase data.

\subsection{Positivity of the limiting Gram
profile}\label{positivity-of-the-limiting-gram-profile}

Define the even function \[
K(x)=\int_0^1 t\,[\alpha\cos(2t)+\beta t\sin(2t)]\cos(xt)\,dt .
\] By construction \(K(2)=1\), \(K'(C.2)=0\). We prove \[
K(x)<1\quad(x\ne\pm2),\qquad K''(\pm2)<0. \tag{C.5}
\] This global test matters since a cheaper formal interpolation could
fail nonnegativity.

For reproducible bounds set
\(C(y)=\int_0^1 t\cos(yt)\,dt=\sin y/y+(\cos y-1)/y^2\) with the
removable value at zero, and \(S(y)=\int_0^1 t^2\sin(yt)\,dt=-C'(y)\).
The entries of \(G\) are \(1/4+C(4)/2\), \(S(4)/2\), \(1/8+C''(C.4)/2\)
in order \(11,12,22\). In particular \[
9.67130<\alpha<9.67132,\qquad -0.36659<\beta<-0.36656 .
\] One rational check uses \(C^{(j)}(4)\) for \(j=0,1,2\) from the
polynomial \(\sum_{n=0}^{16}(-1)^n y^{2n}/[(2n)!(2n+2)]\) differentiated
\(j\) times. Enclose each by adding and subtracting
\(4^{34-j}/[(34-j)!\,36]\) by the alternating tail. Substitute the
resulting intervals into \(\alpha=G_{22}/\det G\),
\(\beta=-G_{12}/\det G\).

\subsection{Between the pins and out to
4}\label{between-the-pins-and-out-to-4}

Let \(b(t)=\alpha\cos(2t)+\beta t\sin(2t)\). It changes sign exactly
once from positive to negative at \(t_0\in(0,\pi/4)\), since it is
strictly decreasing up to \(\pi/4\) and negative thereafter. Set
\(g(t)=t^2 b(t)\sin(2t)\). Then \(\int g=0\) and \[
-K'(x)=\int_0^1 g(t)\frac{\sin(xt)}{\sin(2t)}\,dt.
\] For \(0<x<2\) the ratio increases strictly in \(t\) because
\(y\cot y\) decreases on \((0,\pi)\). Subtracting its value at \(t_0\)
from the ratio gives a strictly negative integral. For \(2<x\le4\) the
ratio decreases strictly up to \(\min(1,\pi/x)\) and is nonpositive
thereafter. Its value at \(t_0\) is positive since \(4t_0<\pi\). The
same subtraction gives a strictly positive integral. Thus \(K\)
increases to 2 and then decreases to 4 on the positive half-axis.
Differentiating the ratio in \(x\) at 2 gives \(t\cot(2t)\), strictly
decreasing in \(t\), so \(-K''(C.2)>0\) by the same sign argument. In
particular the voltage between the pins has a strictly positive limiting
margin away from the endpoints.

\subsection{Outer oscillations}\label{outer-oscillations}

Product-to-sum gives \[
K(x)=\tfrac\alpha2[C(x-2)+C(x+2)]
+\tfrac\beta2[S(2+x)+S(2-x)] .
\] The second term has magnitude at most \(0.367/3\). The following
bounds are upper bounds, as required for \(1-K\).

\begin{itemize}
\tightlist
\item
  For \(4\le x\le4.4\), \(C(x-2)\le C(2)<0.102\) since \(C\) decreases
  to \(\pi\) on \([0,\pi]\). Also \(C(x+2)\le0.12/6\) by
  \(\sin y\le\max(0,y-2\pi)\) on \([6,6.4]\).
\item
  For \(4.4\le x\le8\), \(C(x-2)\le0\) by \(C(2.4)<0\), monotonicity up
  to \(\pi\), and the formula on \([\pi,2\pi]\). Also
  \(C(x+2)\le1/6.4\).
\item
  For \(x\ge8\), discard the nonpositive cosine-minus-one terms.
  Combining the sine terms bounds the sum of the two \(C\) values by \[
  \frac{2x|\cos2|+4|\sin2|}{x^2-4}\le\frac{0.84x+3.64}{x^2-4}\le\frac{10.36}{60}.
  \]
\end{itemize}

The elementary inequalities used here follow, for example, by the
alternating sine and cosine series through degrees 15 and 16 with the
next terms bounding the errors at 2 and 2.4. In all three ranges
\(K(x)\le(9.672/2)(10.36/60)+0.367/3<0.96\). Evenness completes (C.5).
This argument bounds positive overshoot only. An absolute bound by one
is unnecessary.

\subsection{Exact finite construction and passage from the
profile}\label{exact-finite-construction-and-passage-from-the-profile}

Take \(\tau=2L/N\), \(r=e^{-\tau}\) and \(a=-r\) in the midpoint
coordinate. The peak lies opposite the midpoint. Let \[
P=\frac{1-r^2}{1+r^2+2r\cos u},\quad
T=1+2\sum_{k=1}^N(-r)^k\cos(ku),\quad
b_0=\min P=\tanh(\tau/2).
\] Write \(A=T(2/N)\) and \(D=-T'(2/N)/N\). Define \[
\lambda_N=G_N^{-1}\binom{1}{D/A},\qquad
K_N(x)=\frac1{N^2}\sum_{k=1}^N k\,\lambda_N^T v(k/N)\cos(kx/N).
\] Use the voltage and real periodic phase correction \[
\begin{aligned}
V(\theta)&=T(u)-A K_N(Nu),\\
g_N(\theta)&=2\sum_{k=1}^N\frac{(-r)^k}{k}\sin(ku)
-\frac A{N^2}\sum_{k=1}^N\lambda_N^Tv(k/N)\sin(ku),
\qquad u=\theta-2/N.
\end{aligned} \tag{C.6}
\] The second row differentiates to \(V-1\). The finite equation gives
\(K_N(2)=1\) and \(-K_N'(C.2)=D/A\). Thus the two values and the two
physical derivatives vanish exactly, by evenness of this witness. This
symmetry is a construction choice.

To justify the inverse and the sign, the omitted geometric series has
ratio \(-r e^{iu}\) and \(r^N=N^{-2}\). Globally
\(\|P-T\|_\infty\le 2r^{N+1}/(1-r)=O(1/(NL))=o(b_0)\). On \(|u|\le1\)
its derivatives of orders \(j=0,1,2\) are \(O(N^{j-2})\) since
\(|1+r e^{iu}|\ge1\). There \(P''=O(b_0)\) and \(P'(0)=0\). Consequently
\[
A=b_0+O(b_0/N^2+N^{-2})\sim L/N,\qquad
D=O(b_0/N^2+N^{-2}),\qquad \lambda_N=\lambda+O(N^{-1}).
\] The last assertion uses \(G_N=G+O(N^{-1})\) and invertibility for
large \(N\). On every fixed compact interval in \(x\), \(T(x/N)/A\to1\)
in \(C^2\), and \(K_N\to K\) in \(C^2\) by Riemann sums with bounded
derivatives. Thus the scaled voltage \(T(x/N)/A-K_N(x)\) has strictly
positive second derivative in fixed small neighborhoods of \(\pm2\) for
large \(N\). Its exact double zeros imply strict positivity there off
the pins by Taylor\textquotesingle s formula. On any remaining compact
set avoiding the pins use the positive minimum of \(1-K\) from (C.5).

For completeness this compact argument extends uniformly to the
expanding period. The weights \(t\lambda_N^Tv(t)\) have bounded supremum
and variation on \([0,1]\). Summation by parts gives \[
|K_N(Nu)|\le C/(N|1-e^{iu}|)\le C'/|Nu|,\qquad 0<|u|\le\pi .
\] Take a fixed \(R>4C'\) large enough to include the pin neighborhoods.
Outside \(|Nu|\le R\), \(T/A\ge(b_0-\|P-T\|_\infty)/A=1-o(1)\), while
\(|K_N|\le1/4\). This proves strict positivity everywhere except the two
required instants. The argument covers both parities. In fact the top
cosine coefficient is \(2(-r)^N-(A/N)\lambda_N^Tv(1)\). The second term
dominates in magnitude since \(\alpha\cos2+\beta\sin2<0\), so the
witness has degree exactly \(N\) eventually.

\subsection{Cost and closure}\label{cost-and-closure}

The band error relative to \(P\) and the absent tail have disjoint
derivative spectra. Equation (C.2) at the trial center gives \[
H\le\frac{A^2}{4N^2}\lambda_N^TG_N\lambda_N
+\sum_{k>N}\frac{r^{2k}}k
\le\frac{A^2}{4N^2}(\alpha+O(N^{-1}))
+\frac{r^{2N+2}}{(N+1)(1-r^2)} .
\] The last term is \(O(N^{-4}/L)\). The notch in (C.6) is itself a
finite sum. Neither multiplication by a window nor a subsequent
truncation is used. Thus there is no further voltage tail, and (C.2)
bounds the full exponential including every generated Floquet mode. With
\(b_0=\tanh(L/N)\) this upper estimate matches the lower bound in this section and proves
(C.1).

The even Gram block suffices because the leading target data are equal
values and zero scaled slopes. The discarded combinations cannot improve
the universal lower bound, and the explicit admissible pulse satisfies
them exactly. This conclusion concerns separation \(4/N\) only. It
identifies no exact finite-\(N\) optimizer.

\section{Uniform two-notch law below the bandwidth scale}

\subsection{1. Law and sharp uniform
error}\label{law-and-sharp-uniform-error}

Use \(z=e^{-i\theta}\), \(f=\sum f_k z^k\), \(d\mu=d\theta/(2\pi)\),
\(L=\log N\) and \(\ell=\log L\). Let \(M_N(s)\) be the infimum of \[
H=\sum_{j\ge1}j|U_{-j}|^2,\qquad U=e^{-i(\theta+g_N)},\quad
V=1+g_N'\ge0,\qquad V(0)=V(s)=0
\] for real periodic trigonometric \(g_N\) of degree at most \(N\). The
mean voltage is one. Every Floquet sideband is retained. The positive
sideband count equals \(1+H\).

Let \(\rho_N>0\) be \textbf{any} envelope tending to zero. Write
\(d=Ns\), \(b=d/2\). Uniformly for \(0<d\le\rho_N\), \[
\boxed{\displaystyle
\frac{N^4 M_N(s)}{2L^2}
=1+\frac{d^2}{48}-\frac{\ell}{L}
+O\left(d^4+\frac{d^2\ell}{L}+\frac1L\right).} \tag{Dbl.1}
\] In particular the coefficient is 2 for every such sequence, including
exponentially small separations. The ratio to the one-pin infimum tends
uniformly to four. The \textbf{sharp worst-case relative error} of the
coefficient-2 approximation is \[
\boxed{\displaystyle
\sup_{0<Ns\le\rho_N}\left|\frac{N^4 M_N(s)}{2L^2}-1\right|
=(1+o(1))\max\left\{\frac{\ell}{L},
\left|\frac{\rho_N^2}{48}-\frac{\ell}{L}\right|\right\}.} \tag{Dbl.2}
\] The order is \(\Theta(\rho_N^2+\ell/L)\). The two corrections can
cancel along a particular path. Without a specified envelope there is no
common vanishing rate depending only on \(N\) for all paths.

We prove a more precise uniform estimate that retains the full spacing
dependence. Use \[
v_b(t)=\binom{\cos(bt)}{t^2\operatorname{sinc}(bt)},\quad
G_b=\int_0^1 t\,v_b(t)v_b(t)^Tdt,\quad
\alpha=\alpha(b)=e_1^T G_b^{-1}e_1,
\] where \(\operatorname{sinc}(y)=\sin(y)/y\) with continuous value 1
and \(e_1=(1,0)^T\). Define \(w>0\) by \[
w+\log w=2L+\tfrac12\log(8/\alpha).
\] Then \[
\boxed{\displaystyle
N^4 M_N(s)=\frac{\alpha}{16}(w^2+w)-\frac{3\alpha}{32}+O(1/L).} \tag{Dbl.3}
\] The remainder bound in (Dbl.3) is sufficient for (Dbl.1)--(Dbl.2). We
do not claim its optimality. All constants below are independent of a
lower cutoff on \(d\). The threshold for \(N\) need only ensure the
smallness conditions on \(1/N\) and \(\rho_N\).

The earlier two-pin section supplies the centering, missing-tail calculation and finite Gram framework. The proof here keeps exact divided data throughout.

\subsection{2. Four exact conditions and a uniformly regular
matrix}\label{four-exact-conditions-and-a-uniformly-regular-matrix}

Rotate to \(u=\theta-s/2\) and scale by \(x=Nu\). The pins are exactly
\(x=\pm b\). For \(F(x)=W(x/N)\) in this coordinate define \[
\begin{aligned}
A W&=\tfrac12(F(b)+F(-b)),\\
B W&=-\frac{F'(b)-F'(-b)}{2b}=-\tfrac12\int_{-1}^1 F''(by)\,dy,\\
C W&=\frac{F(b)-F(-b)}{2b}=\tfrac12\int_{-1}^1 F'(by)\,dy,\\
D W&=\frac3{b^2}\left(\frac{F'(b)+F'(-b)}2-C W\right)
=\tfrac34\int_{-1}^1(1-y^2)F'''(by)\,dy .
\end{aligned} \tag{Dbl.4}
\] Integration by parts gives the last identity. These are equivalent to
the two values and two slopes for each \(b>0\). All vanish for the
physical voltage because nonnegativity implies zero slope at each zero.
All estimates use the integral versions. In particular no error is
divided by the separation.

The even pair \((A,B)\) acts on \(\cos(ku)\) by \(v_b(k/N)\) and
annihilates sines. The odd pair \((C,D)\) annihilates cosines. Its sine
column tends to \((t,-t^3)^T\) by (Dbl.4). We relax the odd pair in the
lower bound and impose it exactly by symmetry only in the witness.
Define \[
G_{N,b}=N^{-2}\sum_{k=1}^N k v_b(k/N)v_b(k/N)^T.
\] Uniform bounds on the functions and their first \(t\) derivatives
give \(G_{N,b}=G_b+O(N^{-1})\). Since \[
G_0=\begin{pmatrix}1/2&1/4\\1/4&1/6\end{pmatrix},
\qquad G_0^{-1}e_1=(8,-12)^T,
\] both inverses are uniformly bounded. Expanding in \(b^2\) gives \[
\alpha(b)=8+\tfrac23 b^2+O(b^4). \tag{Dbl.5}
\] Indeed the derivative of \(v_b\) in \(b^2\) at zero is
\((-t^2/2,-t^4/6)^T\). The derivative of the inverse quadratic form is
\(-2\int_0^1 t(8-12t^2)(-4t^2+2t^4)\,dt=2/3\). The use of \(G_b\) rather
than \(G_0\) in (Dbl.3) is essential when \(b\) decays slowly.

\subsection{3. Centering and the forced
phase}\label{centering-and-the-forced-phase}

Use \(z=e^{-iu}\) after the rotation. For real phases put \[
E(h,g)=\Re\sum_{k\ge1} k h_k\bar g_k,\quad E(h)=E(h,h),\quad
J(h)=\sum_{k\ge1}|h_k|^2,\quad Q(h)=E(h)-J(h).
\] Write \(B_a=(z-a)/(1-\bar a z)\), \(r=|a|<1\),
\(P_a=(1-r^2)/|z-a|^2\), \(C_a h=h\circ B_a^{-1}\). Up to rotation take
\(U=B_a e^{-ih}\), \(h'=V-P_a\), \(q=C_a h\). For every center \[
H=\sum_{k\ge2}(k-1)|(e^{-iq})_{-k}|^2\le E(q)=E(h)
=\sum_{k\ge1}|V_k-\bar a^k|^2/k. \tag{Dbl.6}
\] Indeed \(\mathcal D(f)=\sum|k||f_k|^2\) equals the double integral of
the squared chord quotient against normalized measures. Under disk
automorphisms the Jacobians cancel, preserving \(\mathcal D\) and the
real form \(E\). Winding gives \(\mathcal D(U)=1+2H\). The transformed
map is \(ze^{-iq}\), and the zero-winding factor splits its energy
equally between signs. The exponential contracts distances from the real
line to the circle.

For the lower bound choose an interior zero \(a\) of the harmonic
extension of \(U\), which exists by boundary degree. The mean-value
property and a constant rotation make \(F_*=ze^{-iq}\) have zero mean
and nonnegative first coefficient. Then \[
E(q)=O(H),\qquad |q_1|=O(H),\qquad H=Q(q)+O(H^{4/3}). \tag{Dbl.7}
\] For completeness, Parseval gives
\(\sum_{|k|\ge2}(|k|-1)|(F_*)_k|^2=2H\) and \(|(F_*)_{-1}|^2\le H\).
Hence \(\|F_*-z\|_2^2+\mathcal D(F_*-z)=O(H)\). Monotonicity gives
\(-q'\le1\). Integrating \(|e^{-iq}-1|^2(-q')\) on a forward arc from a
maximum to a minimum bounds \(2l-4|\sin(l/2)|\) by
\(2\pi\|F_*-z\|_2^2\), where \(l\) is the oscillation. On a suitable
branch \(\|q\|_\infty=O(H^{1/3})\), \(\|q\|_2^2=O(H)\). The inverse
phase is Lipschitz there, and shifting \(F_*-z\) by \(z^{-1}\) costs at
most its squared \(L^2\) norm in addition to \(\mathcal D\). Thus
\(E(q)=O(H)\). The exponential remainder has Lipschitz constant
\(O(H^{1/3})\) and modulus at most \(q^2/2\). Applying these bounds in
(Dbl.6) before squaring and to \((F_*)_0=0\), respectively, gives
(Dbl.7).

\subsection{3.1 Projection at the exact pin
positions}\label{projection-at-the-exact-pin-positions}

Let \(T=P_{a,N}\) be the symmetric truncation, \(Y=(AT,BT)^T\),
\(\gamma=G_{N,b}^{-1}Y\). Split \(h=h_p+h_t+u_f\) with \[
h_p(u)=-N^{-2}\sum_{k=1}^N\gamma^Tv_b(k/N)\sin(ku),
\qquad h_t'=-(P_a-T),\quad (h_t)_0=0 .
\] Then \((A,B)h_p'=-Y\) and \(u_f'\) is band limited with
\((A,B)u_f'=0\). In the real inner product
\(E(h_p,u_f)=-\gamma^T(Au_f',Bu_f')^T/(4N^2)=0\), and the tail is
disjoint. For \(y=C_a(h_p+h_t)\), \[
E(q,y)=E(y)=X=B_*+T_*,\quad
B_*=\frac{Y^TG_{N,b}^{-1}Y}{4N^2},\quad
T_*=\sum_{k>N}r^{2k}/k. \tag{Dbl.8}
\] In particular \(X\le E(q)\). This exact projection is valid for every
direction of \(a\) and every nonsymmetric input.

\subsection{3.2 Localization without any spacing
denominator}\label{localization-without-any-spacing-denominator}

Write \(c=\alpha/16\). For the lower bound restrict to
\(N^4H\le c(w^2+w)+1\). Larger costs already suffice. In particular
\(H=O(L^2/N^4)\), \(w\sim2L\) uniformly. Equations (Dbl.7)--(Dbl.8) give
\(|Y|\le CL/N\). Thus \(r=0\) is impossible since it gives \(AT=1\). Put
\(p=-N\log r\). Retaining \(\lfloor N/L\rfloor\) terms after \(N\) gives
\[
c_1 L^{-1}e^{-2p(1+1/L)}\le T_*\le CL^2/N^4.
\] Consequently \(p\ge2L-\tfrac32\ell-O(1)\), \(1-r\gtrsim L/N\) and
\(r^N\lesssim L^{3/2}/N^2\). The geometric tail at each angle satisfies
\[
|T-P_a|/P_a\le 2r^{N+1}|1-\bar a z|/(1-r^2)\lesssim\sqrt L/N.
\] Both pinned Poisson values are therefore at most \(CL/N\) by the
average bound and positivity. Since \(P_a\ge(1-r)/(1+r)\), this gives
\(1-r\asymp L/N\), \(p\asymp L\) and \(|1-a|\ge c_2>0\). The last
assertion uses \(|z-a|^2=(1-r^2)/P_a\) at a pin and \(|z-1|\le b/N\)
there.

On a fixed arc about \(u=0\) separated from \(a\), the derivatives of
\(P_a\) through order four are \(O(L/N)\), and \[
N^{-j}|(P_a-T)^{(j)}|\le C r^{N+1},\qquad 0\le j\le4,
\] by differentiation of \(2\Re[(\bar a z)^{N+1}/(1-\bar a z)]\). The
integral formula (Dbl.4) gives \[
AT\ge\tanh(p/(2N))-C r^{N+1},\qquad
|BT|\le C(L/N^3+r^{N+1}).
\] Thus (Dbl.8) yields the uniform sharp band bound \[
N^4 B_*\ge c p^2-O(L^{5/2}/N+L^4/N^2). \tag{Dbl.9}
\] Indeed replacing the inverse matrix by \(G_b^{-1}\) costs
\(O(L^2/N)\) after scaling, the second datum and the truncation cost
\(O(L^{5/2}/N)\), and the cubic error of the hyperbolic tangent costs
\(O(L^4/N^2)\). No estimate has a factor \(b^{-1}\).

\subsection{4. The centered tail at uniform
precision}\label{the-centered-tail-at-uniform-precision}

Write \(y_p=C_a h_p\), \(y_t=C_a h_t\). For real \(f\),
\(2J(C_a f)\le\int f^2P_a\,d\mu\). On the separated arc \(P_a=O(L/N)\)
and \(\|h_p\|_2^2=O(|\gamma|^2/N^3)\). Outside that arc summation by
parts gives \(|h_p|\le C|\gamma|/N^2\) since \(v_b\) has uniformly
bounded variation. Also \(\|h_t\|_2^2\le2T_* /(N+1)\) and
\(\|P_a\|_\infty\lesssim N/L\). Hence \[
N^4 J(y_p)=O(L^3/N^2),\qquad J(y_t)\le CT_*/L. \tag{Dbl.10}
\] Completing the square against \(y\) on each mode \(k\ge2\) gives \[
\begin{aligned}
Q(q)&\ge 2X-2\Re(q_1\bar y_1)-\sum_{k\ge2}\frac{k^2}{k-1}|y_k|^2,\\
\sum_{k\ge2}\frac{k^2}{k-1}|y_k|^2
&=X+J(y)-2|y_1|^2+\sum_{k\ge2}\frac{|y_k|^2}{k-1}.
\end{aligned} \tag{Dbl.11}
\] The first-mode pairing is \(O(H^{3/2})\) by (Dbl.7)--(Dbl.8). This
avoids assigning a finite dual norm to the uncontrolled first mode of
\(Q\).

\subsection{4.1 Width localization}\label{width-localization}

Put \(G(p)=N^4e^{-2p}/(2p)\), distinct from the matrix \(G_b\). As a
right sum of mesh \(1/N\) for \(e^{-2px}/x\) on \([1,\infty)\), \(T_*\)
differs from its integral by at most \(e^{-2p}/N\). Two integrations by
parts give \[
N^4 T_*=G(p)\left(1-\frac1{2p}+O(p^{-2}+p/N)\right). \tag{Dbl.12}
\] Using (Dbl.10) and the bound \(1/(k-1)\le1\) in (Dbl.11) first gives
\(N^4H\ge f(p)-o(1)\) with \(f(p)=cp^2+(1-C/L)G(p)\). The equation for
\(w\) implies \(N^4 e^{-2w}=\alpha w^2/8\) and \(G(w)=cw\). Thus
\(f(w)=c(w^2+w)+O(1)\), \(f'(w)=O(1)\) and \(f''\ge2c\) since \(G''>0\).
The cost restriction and the supporting quadratic imply \(|p-w|\le C_0\)
uniformly. In this interval \(G(p)\asymp L\).

\subsection{4.2 Actual shift loss and possible additional
gain}\label{actual-shift-loss-and-possible-additional-gain}

For transparency we give the centered-tail calculation from Section~\ref{centered-variance-of-the-missing-phase} with the present uniform width bounds. The analytic half of \(h_t\) is
\[
F(z)=-i\sum_{k>N}\bar a^k z^k/k .
\] The positive modes of \(y_t\) are those of \(F\circ B_a^{-1}\). Its
constant is \(F(a)=-iT_*\). Parseval with the Poisson Jacobian gives \[
J(y_t)=\sum_{k,j>N}\frac{r^{2\max(k,j)}}{kj}-T_*^2.
\] Indeed for \(k\ge j\) the Poisson average of \(z^k\bar z^j\) is
\(a^{k-j}\). Group the pairs by \(\max(k,j)=N+l\). The \(2l-1\)
denominators can be replaced by \(N^2\) with relative error against the
replacement bounded by \(2l/N\). With \(x=e^{-2p/N}\) the sum of
\((2l-1)x^l\) for \(l\ge1\) is \(x(1+x)/(1-x)^2\), and its weighted mean
of \(l\) is \(O((1-x)^{-1})\). This gives \[
N^4J(y_t)=G(p)/p+O(1/L). \tag{Dbl.13}
\] Here \(N^4 T_*^2=O(L^2/N^4)\). For \(|\zeta|\le1/2\),
\(|B_a^{-1}(\zeta)|\le(r+1/2)/(1+r/2)\le1-(1-r)/3\). Since
\(1-r\ge p/(2N)\) eventually, a geometric majorant gives
\(|F(B_a^{-1}(\zeta))|\le C e^{-p-p/6}/p\). Cauchy\textquotesingle s
coefficient estimate with \(m=\lfloor p/20\rfloor\) gives \[
N^4\sum_{k=1}^m |(y_t)_k|^2\le C N^4 4^m e^{-2p-p/3}/p^2=O(e^{-c_3p}).
\] Above \(m\) use \(1/(k-1)\le1/m\). By (Dbl.10), (Dbl.13) and
Cauchy--Schwarz, \[
N^4 J(y)=G(p)/p+O(1/L),\qquad
N^4\sum_{k\ge2}\frac{|y_k|^2}{k-1}=O(1/L).
\] The estimates involve \(p\) and the separation of the center from the
pin arc only. In particular the free band modes cannot use the vanishing
pin distance to improve the scaled constant.

\subsection{4.3 Scalar lower
inequality}\label{scalar-lower-inequality}

Equations (Dbl.7), (Dbl.9), (Dbl.11)--(Dbl.13) yield \[
N^4H\ge \Phi(p)-O(1/L),\qquad
\Phi(p)=cp^2+G(p)\left(1-\frac{3}{2p}\right).
\] The discarded nonlinear error \(N^4H^{4/3}\) is \(o(1/L)\). Since
\(G'=-(2+1/p)G\), one has \(\Phi'(w)=O(1)\) and \(\Phi''\gtrsim L\)
throughout \(|p-w|\le C_0\) for large \(N\). The supporting quadratic
gives \(\Phi(p)\ge\Phi(w)-O(1/L)\), with \(\Phi(w)=c(w^2+w-3/2)\). This
proves the lower half of (Dbl.3).

\subsection{5. Exact finite witness and the sign inside arbitrarily
small
gaps}\label{exact-finite-witness-and-the-sign-inside-arbitrarily-small-gaps}

Choose \(a=-r\), \(r=e^{-w/N}\) in the midpoint coordinate. Then
\(r^N=\sqrt{\alpha/8}\,w/N^2\). Put \[
P(u)=\frac{1-r^2}{1+r^2+2r\cos u},\quad
T(u)=1+2\sum_{k=1}^N(-r)^k\cos(ku),\qquad A_0=AT=T(b/N).
\] Use \[
\lambda_N=G_{N,b}^{-1}\binom1{BT/A_0},\quad
K_N(x)=N^{-2}\sum_{k=1}^N k\lambda_N^Tv_b(k/N)\cos(kx/N).
\] The actual trial and periodic phase are \[
\begin{aligned}
V(\theta)&=T(u)-A_0 K_N(Nu),\\
g_N(\theta)&=2\sum_{k=1}^N\frac{(-r)^k}{k}\sin(ku)
-\frac{A_0}{N^2}\sum_{k=1}^N\lambda_N^Tv_b(k/N)\sin(ku).
\end{aligned} \tag{Dbl.14}
\] The mean is one, \(1+g_N'=V\), and the finite matrix equation imposes
\(AV=BV=0\). Evenness gives \(CV=DV=0\). Thus
\(W_N(x)=T(x/N)/A_0-K_N(x)\) satisfies the exact identities
\(W_N(\pm b)=W_N'(\pm b)=0\) for each positive \(b\). All primes on
\(W_N\) denote scaled derivatives.

The geometric tail has global norm
\(O(r^{N+1}/(1-r))=O(1/N)=o(\min P)\). On \(|u|\le1\) its derivatives of
orders \(j=0,\ldots,4\) are \(O(N^j r^{N+1})\), and \(P^{(j)}=O(L/N)\)
there. By (Dbl.4) and \(P'(0)=0\), \[
A_0=\tanh(w/(2N))+O(L/N^2),\qquad
BT=O(L/N^2),\qquad
\lambda_N=G_b^{-1}e_1+O(1/N).
\] These are uniform even when the second datum is much smaller than the
individual values. In particular \(\lambda_N=(8,-12)^T+O(b^2+N^{-1})\).
The top cosine coefficient is \(2(-r)^N-(A_0/N)\lambda_N^Tv_b(1)\). In
units of \(w/N^2\) it equals
\(2(-1)^N\sqrt{\alpha/8}+2+O(b^2+N^{-1}+L^2/N^2)\). The odd case can
approach cancellation. Only a degree cap is required, and the
construction uses no division by this coefficient. If desired, exact
degree on both parities follows by taking \(r=\exp[-(w+1/L)/N]\)
\textbf{only when the coefficient vanishes} and checking the small-width
shift as described below.

\subsection{5.1 Fourth-order sign
estimate}\label{fourth-order-sign-estimate}

On each fixed interval \([-R,R]\), uniform Riemann sums and the
derivative estimates give \[
\|W_N-(1-K_0)\|_{C^4([-R,R])}\le C_R(b^2+N^{-1}),\qquad
K_0(x)=\int_0^1 t(8-12t^2)\cos(xt)\,dt .
\] In particular \((1-K_0)^{(4)}(0)=1/6\). Choose \(\eta>0\) fixed so
that \((1-K_0)^{(4)}>1/12\) on \([-\eta,\eta]\). Eventually \(b<\eta\)
and \(W_N^{(4)}\ge1/24\) there, uniformly on the whole envelope. The
exact Hermite remainder, or four applications of Rolle\textquotesingle s
theorem with multiplicities, gives \[
W_N(x)=\frac{W_N^{(4)}(\xi_x)}{24}(x^2-b^2)^2
\ge \frac{(x^2-b^2)^2}{576},\qquad |x|\le\eta, \tag{Dbl.15}
\] where \(\xi_x\) lies in the convex hull of \(-b,b,x\) off the nodes.
At the nodes use equality to zero. On \(|x|\le b\) the coefficient of
\((x^2-b^2)^2\) is \(1/144+O(b^2+N^{-1})\) by the even analytic limiting
profile. Thus the physical midpoint voltage is
\(A_0 b^4(1/144+O(b^2+N^{-1}))\). The bound remains relative even when
\(b^4\) is exponentially small. It follows from exact zeros before any
approximation to the fourth derivative.

\subsection{5.2 Rest of the circle and
parity}\label{rest-of-the-circle-and-parity}

For \(0<x\le2\pi\), write \(1-K_0(x)\) as the integral of
\(t^3(8-12t^2)\) times \((1-\cos(xt))/t^2\). The first factor has zero
integral and changes sign once from positive to negative. The second
strictly decreases by the squared sinc formula. Subtracting its value at
\(t=\sqrt{2/3}\) proves strict positivity. For \(x\ge2\pi\), integration
by parts gives \[
K_0(x)=(-4/x+72/x^3)\sin x+(-28/x^2+72/x^4)\cos x-8/x^2-72/x^4
\le\sqrt{16/x^2+784/x^4}<1.
\] By evenness and compact convergence this handles \(\eta\le|x|\le R\).
Outside, the functions \(t\lambda_N^Tv_b(t)\) have uniformly bounded
variation and supremum. Summation by parts gives
\(|K_N(Nu)|\le C/(N|1-e^{iu}|)\le C'/|Nu|\) for \(0<|u|\le\pi\). Choose
\(R>4C'\). Since \(T/A_0\ge1-o(1)\) globally, the voltage is positive
off the two pins. All estimates hold for both parities, without a
condition on the top coefficient.

For the optional exact-degree check, keep \(b\) fixed for each \(N\) and
let the trial width \(p\) range over \([w,w+1/L]\). All bounds above are
uniform there. The top coefficient multiplied by \(N^2/p\) is \[
2(-1)^N N^2 e^{-p}/p-\tfrac12 (G_b^{-1}e_1)^T v_b(1)+O(N^{-1}+L^2/N^2).
\] The first term changes in magnitude by at least a fixed multiple of
\(1/L\) between the endpoints, and the second is independent of \(p\).
Thus the two coefficients cannot both vanish. This check makes no
assertion about optimal finite-degree waveforms.

\subsection{5.3 Actual sideband cost}\label{actual-sideband-cost}

For the trial at \(p=w\) (or the optional shifted width), \(h=h_p+h_t\)
up to a constant by (Dbl.14), where \(h_p\) is the projected band phase
in (Dbl.8). Thus \(q=y\) may be used in (Dbl.6) without assuming a
harmonic zero. The separated arc estimates and (Dbl.8) now give \[
N^4 B_*=cp^2+O(L^2/N+L^4/N^2),\quad
\|q\|_\infty\le C A_0/N+\frac{2r^{N+1}}{(N+1)(1-r)}=O(L/N^2).
\] Here \(\tanh(p/(2N))\) equals the Poisson minimum at the midpoint.
The exponential remainder on this small range has Lipschitz constant at
most \(\|q\|_\infty\). Taking the difference of the weighted norms in
(Dbl.6) and then squaring gives
\(|H-Q(q)|\le C\|q\|_\infty E(q)=O(L^3/N^6)\). Equations (Dbl.10),
(Dbl.12) and (Dbl.13) apply directly to this trial. Therefore \[
N^4H=\Phi(p)+O(1/L)=c(w^2+w-3/2)+O(1/L).
\] For the optional shift the last equality uses \(\Phi'(w)=O(1)\) and
\(\Phi''=O(L)\) on its interval. This proves (Dbl.3). No clipping,
numerical separation threshold, additional Fourier tail or truncation of
the exponential is involved.

\subsection{6. Uniform error and the singular
endpoint}\label{uniform-error-and-the-singular-endpoint}

The equation for \(w\) gives
\(w=2L-\ell-\log 2+\tfrac12\log(8/\alpha)+O(\ell/L)\) uniformly.
Substitution into (Dbl.3) gives \[
\frac{N^4M_N(s)}{2L^2}=\frac{\alpha}{8}\left(1-\frac{\ell}{L}+O(1/L)\right).
\] By (Dbl.5), \(\alpha/8=1+d^2/48+O(d^4)\). This proves (Dbl.1). Its
error term is uniformly \(o(\rho_N^2+\ell/L)\). The supremum of the
absolute affine expression in \(d^2\) is the larger endpoint magnitude,
including the limiting open endpoint \(d\downarrow0\). That maximum is
comparable with \(\rho_N^2+\ell/L\), proving (Dbl.2). The error order
cannot be improved for the pure coefficient-2 approximation on the
entire envelope.

For every distinct pair, the divided slope condition survives, even when
the two values are arbitrarily close as real numbers. At \(s=0\)
imposing the same voltage value twice supplies only the one-pin
constraint and its automatic zero slope. It does not impose the limiting
curvature condition. Fixed nonzero scaled separation is outside the
quantifiers in (Dbl.1)--(Dbl.3). The conclusions concern exact real
waveforms and infima only.

\section{A uniform Gram law through the coalescing two-notch regime}

\subsection{The full fixed scaled interval from one to four}

\paragraph{Theorem}\label{B0-theorem}

Write \(z=e^{-i\theta}\), \(f=\sum f_k z^k\), \(d\mu=d\theta/(2\pi)\),
and \(L=\log N\). For \(1\le c\le4\) let \(M_N[c]\) be the infimum of \[
H=\sum_{j\ge1}j|U_{-j}|^2,\qquad U=e^{-i(\theta+g_N)},\qquad
V=1+g_N'\ge0,\qquad V(0)=V(c/N)=0
\] over real periodic trigonometric \(g_N\) of degree at most \(N\). The
mean voltage is one. The positive sideband count is \(1+H\).

Set \(b=c/2\), \(e=(1,0)^T\) and define \[
v_b(t)=\binom{\cos(bt)}{t\sin(bt)},\qquad
G_b=\int_0^1 t v_b(t)v_b(t)^Tdt,\qquad
\lambda_b=G_b^{-1}e=\binom{\alpha}{\beta}.
\] The second coordinate uses an unscaled slope in the variable
\(x=N(\theta-c/(2N))\). Dividing this coordinate by \(b\) as in the shrinking-gap analysis
leaves the profile and \(\alpha\) unchanged.

\textbf{The value-and-slope Gram coefficient is sharp throughout the
closed interval}, \[
\boxed{\displaystyle
M_N[c]=\frac{\alpha(b)}4\frac{L^2}{N^4}
\left(1-\frac{\log L}{L}+O(1/L)\right).} \tag{Band.1}
\] More precisely, let \(w>0\) satisfy
\(w+\log w=2L+\tfrac12\log(8/\alpha)\). We obtain \[
\boxed{\displaystyle
N^4 M_N[c]=\frac{\alpha}{16}(w^2+w-3/2)+O(1/L).} \tag{Band.2}
\] All bounds are uniform in \(c\), including for sequences within this
interval. The leading coefficients at \(c=1\) and \(4\) are
approximately \(2.0411\) and \(2.41783\). The proof uses a continuum
sign certificate, not interpolation of these endpoint costs. The finite
trial has exactly the two required zeros, both quadratic, and can have
degree exactly \(N\) on either parity. The lower bound allows
nonsymmetric inputs and extra zeros. No finite optimizer is identified.

The single-separation and shrinking-gap arguments above are included in this manuscript. We now prove a global sign bound for all $1/2\le b\le2$, then transfer it to the finite pulse and its physical cost.

\paragraph{Strict maxima on the inner
interval}\label{B0-strict-maxima-on-the-inner-interval}

Put \(f_b(t)=\lambda_b^Tv_b(t)\) and \[
K_b(x)=\int_0^1 t f_b(t)\cos(xt)\,dt.
\] The two functions in \(v_b\) are independent by their behavior at
zero. Compactness makes the positive Gram matrix uniformly invertible.
The equations give \(K_b(b)=1\), \(K_b'(b)=0\). We will prove \[
K_b(x)<1\quad(x\ne\pm b),\qquad \inf_{b\in[1/2,2]}[-K_b''(b)]>0 . \tag{Band.3}
\]

Since \(\alpha>0\), the ratio \[
\frac{f_b(t)}{t\sin(bt)}=\alpha\frac{\cot(bt)}{t}+\beta
\] is strictly decreasing on \((0,1]\). Indeed \(y+\sin y\cos y>0\)
there for \(y=bt>0\), by integration of \(2\cos^2 y\). The ratio starts
positive. The identity \(\int_0^1 t^2 f_b(t)\sin(bt)\,dt=0\) forces
exactly one sign change, from positive to negative. Denote the integrand
by \(g_b\) and its sign-change point by \(t_b\).

For \(0<x\le3\), \[
-K_b'(x)=\int_0^1 g_b(t)\frac{\sin(xt)}{\sin(bt)}\,dt .
\] The ratio is strictly increasing for \(x<b\) and strictly decreasing
for \(x>b\), by strict decrease of \(y\cot y\) on \((0,\pi)\). Subtract
the ratio at \(t_b\) inside the integral. The derivative of \(K_b\) is
positive before \(b\) and negative after it. Differentiating in \(x\) at
\(b\) replaces the ratio by \(t\cot(bt)\), strictly decreasing. Thus
\(-K_b''(b)>0\), and continuity on the compact interval gives a uniform
lower bound. Evenness handles negative \(x\). In particular there is no
competing maximum at the midpoint.

\paragraph{Certified outer bound}\label{B0-certified-outer-bound}

We prove \(K_b(x)<1\) for every \(x\ge3\). Define \[
C(y)=\int_0^1 t\cos(yt)\,dt,\quad
S(y)=\int_0^1 t^2\sin(yt)\,dt,\quad
U_3(y)=\int_0^1 t^3\cos(yt)\,dt.
\] Write
\(G_b=\left(\begin{smallmatrix}a&h\\h&g\end{smallmatrix}\right)\) and
\(\Delta=ag-h^2\). Product-to-sum gives \[
2a=1/2+C(2b),\qquad 2h=S(2b),\qquad 2g=1/4-U_3(2b).
\] Let \(I=\int_0^1 t v_b(t)\cos(xt)\,dt\). Then \(2I_1=C(x-b)+C(x+b)\)
and \(2I_2=S(x+b)-S(x-b)\). Certify the numerator \[
R=\Delta(1-K_b(x))=\Delta-g I_1+h I_2
\] directly, avoiding interval division.

\subsubsection{Nodes and exact
arithmetic}\label{B0-nodes-and-exact-arithmetic}

On the rectangle \(1/2\le b\le2\), \(3\le x\le70\) take spacing
\(1/100\) in both variables with both endpoints. The appendix computes
all node values by integers. With \(D=10^{14}\) each moment is the floor
of \(D\) times its integrated Taylor polynomial through degree 300,
divided by \(D\). All arguments have magnitude at most 72.
Taylor\textquotesingle s theorem bounds each pre-rounding error by
\(72^{301}/301!<2\cdot10^{-58}\). Thus every moment error is less than
\(2/D\). Each of \(a,h,g,I_1,I_2\) has error at most \(2/D\). Since
their exact magnitudes are at most \(1/2\), the error in each tested
expression below is less than \(10^{-10}\), including the multiplier 25.
The floors are taken on signed values.

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.2000}}
  >{\raggedleft\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.2667}}
  >{\raggedleft\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.2667}}
  >{\raggedleft\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.2667}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Expression
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
Strict lower threshold at computed nodes
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
Bound on absolute second \(b\) derivative
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
Bound on absolute second \(x\) derivative
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\(\Delta\) & 0.004 & 8 & 0 \\
\(11\Delta-g\) & 0.010 & 90 & 0 \\
\(25\Delta\pm h\) (both) & 0.005 & 202 & 0 \\
\(R\) & 0.001 & 13 & 0.5 \\
\end{longtable}

\subsubsection{From nodes to every
point}\label{B0-from-nodes-to-every-point}

The integrals give bounds \(1/2,1,2\) for a Gram entry and its first two
\(b\) derivatives, since each differentiation inserts at most two terms
of modulus one per original product. For \(I_j\) the corresponding
bounds are all \(1/2\) in either variable. The product rule gives the
table. In particular a Gram product has second derivative bounded by
\(1+2+1=4\) and each product of a Gram entry and an \(I_j\) by
\(1+1+1/4\). The absolute value in the integer test represents two
separate smooth inequalities.

For mesh \(h_0=1/100\) the linear interpolation error is at most
\(h_0^2\|f''\|_\infty/8\). Successive linear interpolation in the two
variables adds the two bounds because interpolation is a sup-norm
contraction. No mixed derivative is needed. Subtracting the errors and
\(10^{-10}\) from the thresholds proves on the \textbf{whole rectangle}
\[
\Delta>0.0038,\qquad \alpha=g/\Delta<11,\qquad |\beta|<25,
\qquad R>0.0008 .
\] The exact integer test was executed, and its reproduction code and
integer minima appear below.

\subsubsection{Infinite remainder}\label{B0-infinite-remainder}

For \(x\ge70\) integration by parts gives \(|C(y)|\le1/y+2/y^2\) and
\(|S(y)|\le2/y\) for \(y>0\). Thus \[
|K_b(x)|\le \frac{11+50}{x-2}+\frac{22}{(x-2)^2}<0.91.
\] Together with the inner-interval argument this proves (Band.3). The finite certificate
uses a one-sided upper bound for \(K_b\) on the compact rectangle. A
negative lobe of magnitude greater than one creates no obstruction.

\paragraph{Exact finite construction and
zeros}\label{B0-exact-finite-construction-and-zeros}

Use \(u=\theta-c/(2N)\) and \(x=Nu\). For a voltage \(W\) in the \(u\)
coordinate let \[
A W=\tfrac12[W(b/N)+W(-b/N)],\qquad
B W=-\frac{W'(b/N)-W'(-b/N)}{2N}.
\] These functionals on \(\cos(ku)\) give the two entries of
\(v_b(k/N)\) and annihilate sines. At both zeros the physical slopes
must vanish. Thus every admissible voltage obeys \(AV=BV=0\). We will
use only these necessary conditions for the lower bound. At even data
with equal values and zero slopes, the odd block of the full Gram
problem has zero target and is orthogonal to the even block. The trial
enforces both odd conditions exactly.

Write \(\kappa=\alpha/16\). Choose a width \(p=w\) initially, allowing
\(w\le p\le w+1/L\) below. Set \(r=e^{-p/N}\) and \[
P(u)=\frac{1-r^2}{1+r^2+2r\cos u},\qquad
T(u)=1+2\sum_{k=1}^N(-r)^k\cos(ku),\qquad A_0=AT .
\] The peak lies opposite the midpoint. Use the exact finite system \[
\begin{aligned}
G_{N,b}&=N^{-2}\sum_{k=1}^N k v_b(k/N)v_b(k/N)^T, &
\lambda_N&=G_{N,b}^{-1}\binom{1}{BT/A_0},\\
K_N(x)&=N^{-2}\sum_{k=1}^N k\lambda_N^Tv_b(k/N)\cos(kx/N).
\end{aligned}
\] Here and below the dependence of \(K_N\) on \(b,p\) is implicit. Take
\[
\begin{aligned}
V(\theta)&=T(u)-A_0K_N(Nu),\\
g_N(\theta)&=2\sum_{k=1}^N\frac{(-r)^k}{k}\sin(ku)
-\frac{A_0}{N^2}\sum_{k=1}^N\lambda_N^Tv_b(k/N)\sin(ku).
\end{aligned} \tag{Band.4}
\] Then \(1+g_N'=V\) and \(V_0=1\). By the finite system \(K_N(b)=1\)
and \(-K_N'(b)=BT/A_0\). Evenness gives both values and slopes exactly
at \(\pm b\) in the scaled coordinate.

The constants in the following estimates are uniform. Indeed \(\alpha\)
is bounded above and away from zero and \(w\sim2L\), so
\(r^N=O(L/N^2)\). The geometric remainder \(P-T\) is \(O(1/N)\)
globally. On \(|u|\le1\), its derivatives of orders \(j=0,1,2\) are
\(O(N^j r^{N+1})\) since \(|1+re^{iu}|\ge1\). On that arc
\(P^{(j)}=O(L/N)\) and \(P'(0)=0\). Consequently \[
A_0=\tanh(p/(2N))+O(L/N^2),\qquad BT=O(L/N^2).
\] Uniform Riemann sums and uniform invertibility give
\(G_{N,b}=G_b+O(N^{-1})\) and \(\lambda_N=\lambda_b+O(N^{-1})\). For
each fixed \(R_0\) we therefore have \[
\left\|T(x/N)/A_0-K_N(x)-(1-K_b(x))\right\|_{C^2([-R_0,R_0])}
\le C_{R_0}/N. \tag{Band.5}
\] The Riemann integrands after up to two scaled derivatives have
uniformly bounded \(t\) derivatives. This justifies (Band.5) for moving
\(b\) as well.

By (Band.3) and compactness there are fixed disjoint neighborhoods
\(|x\mp b|<\delta\) with \(0<\delta<1/4\) where \(-K_b''\) is bounded
below by a positive constant independent of \(b\). Equation (Band.5) and
the exact double zeros give a positive lower bound proportional to
\((x\mp b)^2\) for the normalized finite voltage there, off the nodes.
On the compact complement inside \([-R_0,R_0]\) the minimum of
\(1-K_b(x)\) over both variables is strictly positive. Finally
\(t\lambda_N^Tv_b(t)\) has uniformly bounded variation and supremum.
Summation by parts gives \(|K_N(Nu)|\le C/(N|1-e^{iu}|)\le C'/|Nu|\) for
\(0<|u|\le\pi\). Take \(R_0>\max(70,4C')\). Since \(T/A_0\ge1-o(1)\)
globally by the minimum of \(P\) and the tail bound, there are no
further zeros. This proves positivity including the segment between the
pins and the parts of the circle outside the compact scaled region.

\textbf{Top harmonic.} Its cosine coefficient is
\(2(-r)^N-(A_0/N)\lambda_N^Tv_b(1)\). After multiplication by \(N^2/p\)
this is \[
2(-1)^N N^2 e^{-p}/p-\tfrac12\lambda_b^Tv_b(1)+O(N^{-1}+L^2/N^2).
\] The first term changes in magnitude by at least a fixed multiple of
\(1/L\) from \(p=w\) to \(p=w+1/L\) since
\(N^2e^{-w}/w=\sqrt{\alpha/8}\). The second is independent of \(p\).
Thus these two coefficients cannot both vanish. If exact degree is
wanted choose \(w\) unless its coefficient vanishes, then use \(w+1/L\).
The cost estimate below covers both choices.

\paragraph{Full lower bound and sharp
projection}\label{B0-full-lower-bound-and-sharp-projection}

For clarity we give the uniformity checks behind the stronger error in
(Band.2). They also show why omitting the odd constraints from the lower
bound loses no leading cost.

\subsubsection{Centering the nonlinear hole
sum}\label{B0-centering-the-nonlinear-hole-sum}

After midpoint rotation use \(z=e^{-iu}\). For real phases write
\(E(h,g)=\Re\sum_{k\ge1}k h_k\bar g_k\), \(E(h)=E(h,h)\),
\(J(h)=\sum_{k\ge1}|h_k|^2\) and \(Q=E-J\). Use
\(B_a=(z-a)/(1-\bar a z)\), \(P_a=(1-r^2)/|z-a|^2\), \(r=|a|<1\),
\(C_a h=h\circ B_a^{-1}\). Up to rotation take \(U=B_a e^{-ih}\),
\(h'=V-P_a\), \(q=C_a h\). Then \[
H=\sum_{k\ge2}(k-1)|(e^{-iq})_{-k}|^2\le E(q)=E(h)
=\sum_{k\ge1}|V_k-\bar a^k|^2/k . \tag{Band.6}
\] Indeed \(\mathcal D(f)=\sum |k||f_k|^2\) is the double integral of
the squared chord quotient. Its two boundary Jacobians cancel under disk
automorphisms. Winding gives \(\mathcal D(U)=1+2H\). The transformed map
is \(ze^{-iq}\), and the zero-winding factor splits its energy equally
between signs. The exponential contracts real distances to chord
distances.

For the lower estimate use an interior zero \(a\) of the harmonic
extension of \(U\), which exists by boundary degree. Conformal
invariance of harmonicity and rotation make \(F=ze^{-iq}\) have
\(F_0=0\), \(F_1\ge0\). As in (Z.3), \[
E(q)=O(H),\qquad |q_1|=O(H),\qquad H=Q(q)+O(H^{4/3}). \tag{Band.7}
\] Indeed Parseval gives \(\sum_{|k|\ge2}(|k|-1)|F_k|^2=2H\) and
\(|F_{-1}|^2\le H\), whence \(\|F-z\|_2^2+\mathcal D(F-z)=O(H)\).
Monotonicity gives \(-q'\le1\). Integrating \(|e^{-iq}-1|^2(-q')\)
forward from maximum to minimum bounds \(2d-4|\sin(d/2)|\) by
\(2\pi\|F-z\|_2^2\), with \(d\) the oscillation. Thus a branch has
\(\|q\|_\infty=O(H^{1/3})\) and \(\|q\|_2^2=O(H)\). The inverse phase is
Lipschitz on that arc and shifting \(F-z\) by \(z^{-1}\) adds at most
its squared \(L^2\) norm to \(\mathcal D\). This gives \(E(q)=O(H)\).
The exponential remainder has modulus at most \(q^2/2\) and Lipschitz
constant \(O(H^{1/3})\) on the arc. Apply these to \((e^{-iq})_{-1}=0\)
and to the norm in (Band.6) before squaring. This proves (Band.7)
independently of \(b\).

\subsubsection{Exact forced band and missing
harmonics}\label{B0-exact-forced-band-and-missing-harmonics}

Write \(T=P_{a,N}\) for the symmetric truncation at this possibly
complex center, \(Y=(AT,BT)^T\), \(\gamma=G_{N,b}^{-1}Y\). Split
\(h=h_p+h_t+h_f\) with \[
h_p=-N^{-2}\sum_{k=1}^N\gamma^Tv_b(k/N)\sin(ku),\qquad
h_t'=-(P_a-T),\qquad (h_t)_0=0 .
\] The free derivative \(h_f'\) is band limited and \(Ah_f'=Bh_f'=0\).
Its phase pairing with \(h_p\) vanishes since that pairing is
\(-\gamma^T(Ah_f',Bh_f')^T/(4N^2)\). The tail is disjoint. Therefore for
\(y=C_a(h_p+h_t)\), \[
E(q,y)=E(y)=X=B_*+T_*,\qquad
B_*=\frac{Y^TG_{N,b}^{-1}Y}{4N^2},\quad T_*=\sum_{k>N}r^{2k}/k. \tag{Band.8}
\] This holds for arbitrary nonsymmetric inputs. In particular
\(X\le E(q)\).

Restrict to \(N^4H\le\kappa(w^2+w)+1\) since larger costs satisfy the
lower claim. By (Band.7)--(Band.8), \(|Y|\lesssim L/N\) and \(r=0\) is
excluded. Put \(p=-N\log r\). Keeping \(\lfloor N/L\rfloor\) terms gives
\(c_1L^{-1}e^{-2p(1+1/L)}\le T_*\le CL^2/N^4\), hence
\(p\ge2L-\tfrac32\log L-O(1)\), \(1-r\gtrsim L/N\),
\(r^N\lesssim L^{3/2}/N^2\). The geometric series implies
\(|T-P_a|/P_a\le 2r^{N+1}|1-\bar a z|/(1-r^2)=O(\sqrt L/N)\). Both pin
values of \(P_a\) are thus \(O(L/N)\) by the average bound. Since
\(P_a\ge(1-r)/(1+r)\) we have \(p\asymp L\), and \(|1-a|\) is bounded
below by a positive constant because \(|z-a|^2=(1-r^2)/P_a\) at either
pin and \(|z-1|\le2/N\) there.

On a fixed arc about zero the Poisson derivatives through order two are
\(O(L/N)\) and \(N^{-j}|(T-P_a)^{(j)}|\lesssim r^{N+1}\) for \(j\le2\).
The opposite-slope difference uses the integral of the second derivative
over an interval of length \(2b/N\). It follows that \[
AT\ge\tanh(p/(2N))-Cr^{N+1},\qquad |BT|\lesssim L/N^3+r^{N+1},
\qquad N^4B_*\ge\kappa p^2-O(L^{5/2}/N+L^4/N^2). \tag{Band.9}
\] The last estimate uses the \(O(1/N)\) inverse matrix error,
\(|Y|=O(L/N)\) and the cubic error of the hyperbolic tangent. All
constants work on the closed interval.

\paragraph{Uniform error audit}\label{B0-uniform-error-audit}

\subsubsection{Width and shifted quadratic
form}\label{B0-width-and-shifted-quadratic-form}

Set \(y_p=C_a h_p\), \(y_t=C_a h_t\). The change of variable gives
\(2J(C_a f)\le\int f^2P_a\,d\mu\) for real \(f\). On the separated arc
\(P_a\lesssim L/N\) and \(\|h_p\|_2^2\lesssim|\gamma|^2/N^3\). Outside
it summation by parts gives \(|h_p|\lesssim |\gamma|/N^2\) by uniform
variation. For the tail \(\|h_t\|_2^2\le2T_* /(N+1)\) and
\(\|P_a\|_\infty\lesssim N/L\). Thus \[
N^4 J(y_p)=O(L^3/N^2),\qquad J(y_t)\lesssim T_*/L .
\] Completing the square on each mode \(k\ge2\) yields \[
Q(q)\ge X-2\Re(q_1\bar y_1)-J(y)+2|y_1|^2
-\sum_{k\ge2}\frac{|y_k|^2}{k-1}. \tag{Band.10}
\] This follows from \(k^2/(k-1)=k+1+1/(k-1)\) and (Band.8). The first
pairing is \(O(H^{3/2})\) by (Band.7). No dual estimate is applied to
the null first mode of \(Q\).

Let \(G(p)=N^4 e^{-2p}/(2p)\), distinct from the Gram matrix. The sum
\(T_*\) is a right Riemann sum of mesh \(1/N\) for \(e^{-2px}/x\) on
\([1,\infty)\), with error at most \(e^{-2p}/N\). Twice integrating by
parts gives \[
N^4T_*=G(p)(1-1/(2p)+O(p^{-2}+p/N)).
\] First bound the last sum in (Band.10) by \(J(y)\). Equations
(Band.7)--(Band.10) imply \(N^4 H\ge f(p)-o(1)\) with
\(f(p)=\kappa p^2+(1-C/L)G(p)\). Since \(G(w)=\kappa w\),
\(f(w)=\kappa(w^2+w)+O(1)\), \(f'(w)=O(1)\) and \(f''\ge2\kappa\)
eventually. The supporting quadratic and the cost restriction give
\(|p-w|\le C_0\) uniformly. Here \(G(p)\asymp L\).

\subsubsection{Tail loss and remaining free
modes}\label{B0-tail-loss-and-remaining-free-modes}

To check the precision of the centered tail in this setting, take the analytic
half \(F_t(z)=-i\sum_{k>N}\bar a^k z^k/k\) of \(h_t\). The positive
modes of \(y_t\) are those of \(F_t\circ B_a^{-1}\) with constant
\(F_t(a)=-iT_*\) removed. The Poisson integral of \(z^k\bar z^j\) is
\(a^{k-j}\) when \(k\ge j\). Therefore \[
J(y_t)=\sum_{k,j>N}\frac{r^{2\max(k,j)}}{kj}-T_*^2.
\] Group by \(\max(k,j)=N+l\). Replacing \(1/(kj)\) by \(1/N^2\) costs
at most \(2l/N\) relative to the replacement. With \(v=e^{-2p/N}\) the
sum of \((2l-1)v^l\) over \(l\ge1\) is \(v(1+v)/(1-v)^2\) and its
weighted mean of \(l\) is \(O((1-v)^{-1})\). Consequently
\(N^4J(y_t)=G(p)/p+O(1/L)\).

For \(|\zeta|\le1/2\),
\(|B_a^{-1}(\zeta)|\le(r+1/2)/(1+r/2)\le1-(1-r)/3\). Thus
\(|F_t(B_a^{-1}(\zeta))|\le C e^{-p-p/6}/p\) by the geometric majorant
and \(1-r\ge p/(2N)\). For \(m=\lfloor p/20\rfloor\)
Cauchy\textquotesingle s estimate bounds \(N^4\sum_{k=1}^m |(y_t)_k|^2\)
by \(CN^4 4^m e^{-2p-p/3}/p^2\), exponentially small in \(p\). Above
\(m\) use \(1/(k-1)\le1/m\). Including the band by Cauchy--Schwarz gives
\[
N^4J(y)=G(p)/p+O(1/L),\qquad
N^4\sum_{k\ge2}|y_k|^2/(k-1)=O(1/L).
\] No constant here depends on the spacing except through uniformly
bounded matrix and width parameters.

\subsubsection{Matching both sides}\label{B0-matching-both-sides}

Now (Band.7)--(Band.10) give \[
N^4H\ge\Phi(p)-O(1/L),\qquad
\Phi(p)=\kappa p^2+G(p)(1-3/(2p)).
\] The scaled nonlinear error \(N^4H^{4/3}\) is \(o(1/L)\). On
\(|p-w|\le C_0\), \(G'=-(2+1/p)G\) gives \(\Phi'(w)=O(1)\) and
\(\Phi''\gtrsim L\). Hence \(\Phi(p)\ge\Phi(w)-O(1/L)\).

For the actual trial (Band.4), \(h=h_p+h_t\) up to a constant, so take
\(q=y\) without requiring a harmonic zero. Here
\(N^4 B_*=\kappa p^2+O(L^2/N+L^4/N^2)\) by the exact finite construction and the uniform estimates. Summing the phase
coefficients gives \[
\|q\|_\infty\lesssim A_0/N+r^{N+1}/((N+1)(1-r))=O(L/N^2).
\] The exponential remainder in (Band.6) has Lipschitz constant at most
\(\|q\|_\infty\) on the range. Comparing weighted norms before squaring
gives \(|H-Q(q)|\lesssim\|q\|_\infty E(q)=O(L^3/N^6)\). The same tail
estimates therefore yield \(N^4H=\Phi(p)+O(1/L)=\Phi(w)+O(1/L)\) since
\(|p-w|\le1/L\) and \(\Phi''=O(L)\) there. The construction adds no
extra harmonics to the voltage and no sidebands have been removed from
the exponential.

Finally \(\Phi(w)=\kappa(w^2+w-3/2)\) proves (Band.2), and
\(w=2L-\log L+O(1)\) proves (Band.1). This is an interval theorem for
\(1\le c\le4\) only.

\paragraph{Appendix. Reproducible integer certificate for the outer bound}\label{B0-appendix.-reproducible-integer-certificate-for-section-3}

The following Python 3 code uses integer arithmetic for all decisions.
The denominator \(H_0=100^{300}304!\) clears every Taylor coefficient at
arguments \(i/100\) since \(j!(j+p+1)\) divides \(304!\) for the
indicated indices. The common denominator for the four tested numerators
is \(4D^2\). The printout gives their minima in table order.

The exact arithmetic certificate is supplied separately in the
reproducibility package.

Exact minima from the run

\begin{verbatim}
191711951043720527347442324
543594628602725800821865564
327913266414413183686058100
71591421575511561677877858
\end{verbatim}

\subsection{The uniform bridge down to arbitrarily small positive separation}

\paragraph{Result}\label{B1-result}

Write \(L=\log N\), \(b=c/2\), \(z=e^{-i\theta}\), \(f=\sum f_k z^k\)
and \(d\mu=d\theta/(2\pi)\). For \(0<c\le1\) let \(M_N[c]\) be the
infimum of \[
H=\sum_{j\ge1}j|U_{-j}|^2,\qquad U=e^{-i(\theta+g_N)},\qquad
V=1+g_N'\ge0,\qquad V(0)=V(c/N)=0
\] over real periodic trigonometric \(g_N\) of degree at most \(N\). The
mean voltage and winding are one. The positive sideband count is
\(1+H\).

Use \(\operatorname{sinc} y=\sin(y)/y\) with continuous value one and
define \[
v_b(t)=\binom{\cos(bt)}{t^2\operatorname{sinc}(bt)},\quad
G_b=\int_0^1 t v_b(t)v_b(t)^Tdt,\quad
\lambda_b=G_b^{-1}e_1=\binom{\alpha}{\beta},\qquad e_1=\binom10 .
\] For \(b>0\) this divides the preceding second coordinate by \(b\). It
leaves the coefficient \(\alpha\) and the interpolating profile
unchanged. Then \[
\boxed{\displaystyle
M_N[c]=\frac{\alpha(b)}4\frac{L^2}{N^4}
\left(1-\frac{\log L}{L}+O(1/L)\right),\qquad 0<c\le1 .} \tag{Near.1}
\] In fact, for the positive scalar root
\(w+\log w=2L+\tfrac12\log(8/\alpha)\), \[
\boxed{\displaystyle
N^4 M_N[c]=\frac{\alpha}{16}(w^2+w-3/2)+O(1/L).} \tag{Near.2}
\] Every implied constant and the threshold for \(N\) are independent of
\(c\). The assertion includes fixed positive \(c\), arbitrary moving
\(c\), and arbitrarily small real gaps at each sufficiently large \(N\).
No upper envelope tending to zero is required. The conclusion agrees
with the preceding interval result at \(c=1\). The leading coefficient approaches 2 as
\(c\downarrow0\), whereas imposing the same value twice at \(c=0\) gives
the one-pin coefficient \(1/2\).

The new step is an analytic sign bound for the entire closed parameter
interval \(0\le b\le1/2\) combined with a uniform bound after the two
double zeros have been factored out. The proof uses no sampled sign
test. The final two paragraphs verify uniform error transfer for the true hole count.

\paragraph{Exact data and the limiting
profile}\label{B1-exact-data-and-the-limiting-profile}

Rotate to \(u=\theta-c/(2N)\) and put \(x=Nu\). For a voltage \(W\) in
this coordinate let \(F(x)=W(x/N)\). The pins are exactly \(\pm b\) in
\(x\). Use \[
A W=\frac{F(b)+F(-b)}2,\qquad
B W=-\frac{F'(b)-F'(-b)}{2b}
=-\frac12\int_{-1}^1 F''(by)\,dy . \tag{Near.3}
\] The odd combinations are
\((F(b)-F(-b))/(2b)=\tfrac12\int_{-1}^1 F'(by)\,dy\) and \[
\frac3{b^2}\left(\frac{F'(b)+F'(-b)}2-\frac{F(b)-F(-b)}{2b}\right)
=\frac34\int_{-1}^1(1-y^2)F'''(by)\,dy.
\] These identities follow by integration by parts. All four data vanish
because a nonnegative differentiable voltage has zero derivative at each
zero. Only the even pair is needed for the lower bound. The odd data
vanish identically for the witness. No estimate divides an approximation
error by \(b\).

The responses of \((A,B)\) on \(\cos(ku)\) are \(v_b(k/N)\), and they
vanish on sines. The two functions in \(v_b\) are independent by their
behavior at zero, including at \(b=0\). Hence \(G_b\) is uniformly
positive definite by compactness. The finite matrix \[
G_{N,b}=N^{-2}\sum_{k=1}^N k v_b(k/N)v_b(k/N)^T
\] differs from \(G_b\) by \(O(N^{-1})\) uniformly, since the integrands
have uniformly bounded first derivatives. At \(b=0\), \[
G_0^{-1}=\begin{pmatrix}8&-12\\-12&24\end{pmatrix}.
\] Define \[
f_b(t)=\lambda_b^T v_b(t),\qquad
K_b(x)=\int_0^1 t f_b(t)\cos(xt)\,dt.
\] The equations give \(K_b(b)=1\) and \(K_b'(b)=0\) for \(b>0\). At
zero the second equation gives \(K_0''(0)=0\) and \(f_0(t)=8-12t^2\).
Thus \((1-K_0)^{(4)}(0)=1/6\).

\paragraph{Analytic sign certificate on the entire
bridge}\label{B1-analytic-sign-certificate-on-the-entire-bridge}

\subsubsection{Interior, including the segment between the
zeros}\label{B1-interior-including-the-segment-between-the-zeros}

For \(b>0\), the ratio \(f_b(t)/(t\sin(bt))=\alpha\cot(bt)/t+\beta/b\)
decreases strictly on \(0<t\le1\). Here \(\alpha>0\) and \(bt\le1/2\).
As \(g_b(t)=t^2 f_b(t)\sin(bt)\) integrates to zero, \(g_b\) has exactly
one sign change from positive to negative. Now \[
-K_b'(x)=\int_0^1 g_b(t)\frac{\sin(xt)}{\sin(bt)}\,dt .
\] For \(0<x<b\) the multiplier increases strictly with \(t\), and for
\(b<x<\pi\) it decreases strictly, by the decrease of \(y\cot y\) on
\((0,\pi)\). Subtract its value at the sign change. This shows that
\(K_b\) increases to \(b\) and then decreases to \(\pi\) on the positive
half-axis. Differentiating the multiplier in \(x\) at \(b\) gives
\(t\cot(bt)\), strictly decreasing. Hence \(-K_b''(b)>0\) for each
\(b>0\).

At \(b=0\), \(t^3 f_0(t)\) has integral zero and one change from
positive to negative. For \(0<x\le\pi\) the multiplier
\((1-\cos(xt))/t^2\) strictly decreases in \(t\). The same subtraction
gives \(1-K_0(x)>0\). Evenness covers negative \(x\).

\subsubsection{A uniform perturbation bound for the entire frequency
density}\label{B1-a-uniform-perturbation-bound-for-the-entire-frequency-density}

We prove \(\|f_b-f_0\|<0.235\) in \(L^2([0,1],t\,dt)\) for every
\(0\le b\le1/2\). The estimates below use rational decimal bounds. Write
\(y=t^2\), let \(P\) project orthogonally onto the span of \(1,y\), and
put \(F_b=\|f_b\|=\sqrt\alpha\) by the Gram equations. Set
\(m_j=\langle f_b-f_0,y^j\rangle\) for \(j=0,1\). Since
\(\|y^2\|=1/\sqrt{10}\), \[
|m_1|\le \frac{b^2}{6\sqrt{10}}F_b<0.0132 F_b,\qquad
|m_0|\le \frac{b^2}2 |m_1|+\frac{b^4}{24\sqrt{10}}F_b<0.0025 F_b .
\] The first inequality uses
\(\langle f_b,y\operatorname{sinc}(bt)\rangle=0\), and the second uses
\(\langle f_b,\cos(bt)\rangle=1\). By \(G_0^{-1}\), \[
\|P(f_b-f_0)\|^2=8m_0^2-24m_0m_1+24m_1^2<(0.072 F_b)^2 .
\]

To bound the complementary component, first suppose \(F_b\le3.2\). Since
\(\operatorname{sinc}(bt)\ge23/24\), \[
\alpha\le10.24,\qquad
|\beta|/\alpha=(G_b)_{12}/(G_b)_{22}\le\frac{1/4}{(23/24)^2/6}<5/3,
\qquad |\beta|<17.1 .
\] The projection residual of \(y^2\) is \(y^2-y+1/6\) of norm
\(1/\sqrt{360}\) under \(dy/2\). Expand
\(\cos(bt)=1-b^2y/2+b^4y^2/24+R_1\) and
\(y\operatorname{sinc}(bt)=y-b^2y^2/6+R_2\). The alternating tails give
\(|R_1|\le b^6y^3/720\) and \(|R_2|\le b^4y^3/120\). Thus, using
\(\|y^3\|=1/\sqrt{14}\), \[
\|(1-P)f_b\|\le
\frac{10.24/384+17.1/24}{\sqrt{360}}
+\frac{10.24/46080+17.1/1920}{\sqrt{14}}<0.042.
\] By orthogonality
\(\|f_b-f_0\|\le\sqrt{(0.072\cdot3.2)^2+0.042^2}<0.235\). This closes
the assumption since \(F_0=\sqrt8\) and \(\sqrt8+0.235<3.2\). Continuity
excludes a first crossing of \(3.2\).

\subsubsection{Outer half-lines}\label{B1-outer-half-lines}

By Cauchy--Schwarz, \(|K_b(x)-K_0(x)|<0.235/\sqrt2\) for every real
\(x\). For \(x\ge\pi\) set \(q=x^{-2}<0.102\). Integration by parts
gives \[
K_0(x)=(-4/x+72/x^3)\sin x+(-28/x^2+72/x^4)\cos x-8q-72q^2.
\] The squared margin for bounding the oscillatory part by
\(0.8+8q+72q^2\) is \[
(0.8+8q+72q^2)^2-16q(1-18q)^2-q^2(28-72q)^2
=0.64-3.2q-28.8q^2>0 .
\] Hence \(K_0(x)<0.8\) and \(K_b(x)<0.967\) for \(|x|\ge\pi\). This
finishes the full analytic bridge. No inference from either endpoint is
needed.

\paragraph{Uniform factorization and the finite
waveform}\label{B1-uniform-factorization-and-the-finite-waveform}

For the intended upper bound take \(p=w\) or \(w+1/L\), \(r=e^{-p/N}\),
and use the peak opposite the midpoint. Write \[
P_r^-(u)=\frac{1-r^2}{1+r^2+2r\cos u},\qquad
T(u)=1+2\sum_{k=1}^N(-r)^k\cos(ku),\qquad A_0=AT=T(b/N).
\] Define \[
\lambda_N=G_{N,b}^{-1}\binom1{BT/A_0},\qquad
K_N(x)=N^{-2}\sum_{k=1}^N k\lambda_N^Tv_b(k/N)\cos(kx/N).
\] The finite voltage and primitive are \[
\begin{aligned}
V(\theta)&=T(u)-A_0 K_N(Nu),\\
g_N(\theta)&=2\sum_{k=1}^N\frac{(-r)^k}{k}\sin(ku)
-\frac{A_0}{N^2}\sum_{k=1}^N\lambda_N^Tv_b(k/N)\sin(ku).
\end{aligned} \tag{Near.4}
\] Then \(1+g_N'=V\) and \(V_0=1\). The finite system gives \(AV=BV=0\)
exactly. Evenness in \(u\) gives the two remaining data. Thus
\(W_N(x)=T(x/N)/A_0-K_N(x)\) vanishes with its first derivative at
\(\pm b\) for each positive \(b\).

Uniformly \(w\sim2L\) and \(r^N=O(L/N^2)\). The geometric tail
\(P_r^--T\) is \(O(1/N)\) globally. On \(|u|\le1\) its derivatives of
orders \(j\le4\) are \(O(N^j r^{N+1})\) since the denominator
\(1+re^{iu}\) has modulus at least one. On the same arc the Poisson
derivatives are \(O(L/N)\) and \((P_r^-)'(0)=0\). By (Near.3), \[
A_0=\tanh(p/(2N))+O(L/N^2),\qquad BT=O(L/N^2),\qquad
\lambda_N=\lambda_b+O(1/N).
\] In particular \(A_0\asymp L/N\). For every fixed \(R\) the Riemann
integrands after up to four \(x\) derivatives still have uniformly
bounded \(t\) derivatives. Consequently \[
\|W_N-(1-K_b)\|_{C^4([-R,R])}\le C_R/N. \tag{Near.5}
\] The integral in (Near.3) is essential for this bound without a lower
cutoff on \(b\).

\subsubsection{Exact polynomial factor and its scaled
quotient}\label{B1-exact-polynomial-factor-and-its-scaled-quotient}

As an even trigonometric polynomial in \(u\), \(V\) is a polynomial in
\(\cos u\). Since \(\sin(b/N)\ne0\), its zero and zero slope at \(b/N\)
give the exact algebraic factorization \[
V(\theta)=(\cos u-\cos(b/N))^2 P_{N-2}(\cos u)
\] for a real polynomial of degree at most \(N-2\). This uses the
derivative equation as an identity. We never bound a remainder by
dividing by \(\sin(b/N)\). Equivalently the displayed squared factor at
\(u=x/N\) equals \[
\frac{(x^2-b^2)^2}{4N^4}
\operatorname{sinc}^2\!\left(\frac{x+b}{2N}\right)
\operatorname{sinc}^2\!\left(\frac{x-b}{2N}\right).
\]

For a uniform lower estimate write \(W_b=1-K_b\). On \(|x|\le\pi\)
extend the quotient \(W_b(x)/(x^2-b^2)^2\) continuously through all
nodes by the fourth divided difference \[
D_b(x)=[-b,-b,b,b,x]W_b .
\] Indeed the interpolating cubic is zero at the prescribed double
nodes. At \(b=0\), \(W_0\) and its first three derivatives vanish at
zero. The divided difference is the integral of the fourth derivative at
convex combinations of the five nodes over the standard four-simplex of
volume \(1/24\) (by repeated fundamental theorem of calculus). Thus it
is jointly continuous even when all nodes merge. Off the nodes it is
positive by the analytic sign certificate above. At \(x=\pm b\) for \(b>0\) it is
\(-K_b''(b)/(8b^2)>0\). At \((b,x)=(0,0)\) its value is \(1/144\). Hence
\(D_b(x)\ge m_*>0\) on the entire compact rectangle.

Since \(W_N\) satisfies the same exact homogeneous interpolation data at
\(\pm b\), the divided difference of the error in (Near.5) is bounded by
\(C_\pi/(24N)\). Equivalently this follows by subtracting the multiple
of \((x^2-b^2)^2\) that gives an extra zero and applying
Rolle\textquotesingle s theorem four times. We obtain the uniform
polynomial lower bound \[
W_N(x)=(x^2-b^2)^2\,[D_b(x)+O(1/N)]
\ge\tfrac12 m_*(x^2-b^2)^2,\qquad |x|\le\pi. \tag{Near.6}
\] It holds right through the shrinking gap and implies exactly
quadratic zeros whenever \(b>0\). The midpoint value is
\(A_0 b^4[D_b(0)+O(1/N)]\). Its relative sign is secure even for
arbitrarily small positive \(b\).

\subsubsection{Whole period and parity}\label{B1-whole-period-and-parity}

For \(\pi\le |x|\le R\), the outer bound of the analytic sign certificate and (Near.5) give
strict positivity for large \(N\). The functions \(t\lambda_N^Tv_b(t)\)
have uniformly bounded variation and supremum. Summation by parts gives
\(|K_N(Nu)|\le C/(N|1-e^{iu}|)\le C'/|Nu|\) for \(0<|u|\le\pi\). Take
\(R>\max(\pi,4C')\). For \(|Nu|>R\) the Poisson minimum and global tail
give \(T/A_0\ge1-o(1)\), while \(|K_N|\le1/4\). Thus there are no
further zeros.

The highest cosine coefficient multiplied by \(N^2/p\) is \[
2(-1)^N N^2 e^{-p}/p-\tfrac12 f_b(1)+O(N^{-1}+L^2/N^2).
\] The magnitude of the first term changes by at least a fixed multiple
of \(1/L\) between \(w\) and \(w+1/L\), since
\(N^2 e^{-w}/w=\sqrt{\alpha/8}\). The second term does not change. Hence
if exact degree is required the two options cannot both have vanishing
top coefficient, on either parity. Both options have the same cost
precision below.

\paragraph{Uniform reduction of the physical lower
bound}\label{B1-uniform-reduction-of-the-physical-lower-bound}

We spell out the quantitative transfer from the preceding estimates to make
explicit which constants could depend on spacing.

\subsubsection{Nonlinear centering}\label{B1-nonlinear-centering}

Work in the rotated coordinate \(z=e^{-iu}\). For real phases put
\(E(h,g)=\Re\sum_{k\ge1} k h_k\bar g_k\), \(E(h)=E(h,h)\),
\(J(h)=\sum_{k\ge1}|h_k|^2\), \(Q=E-J\). For \(|a|=r<1\), set
\(B_a=(z-a)/(1-\bar a z)\), \(P_a=(1-r^2)/|z-a|^2\),
\(C_a h=h\circ B_a^{-1}\). Up to rotation write \(U=B_a e^{-ih}\),
\(h'=V-P_a\), \(q=C_a h\). Then \[
H=\sum_{k\ge2}(k-1)|(e^{-iq})_{-k}|^2\le E(q)=E(h)
=\sum_{k\ge1}|V_k-\bar a^k|^2/k. \tag{Near.7}
\] Indeed \(\mathcal D(f)=\sum |k||f_k|^2\) is the double integral of
the squared chord quotient. The boundary Jacobians cancel for disk
automorphisms. Winding gives \(\mathcal D(U)=1+2H\). The transformed map
is \(ze^{-iq}\), and the zero-winding factor splits its energy equally
between signs. The exponential contracts real distances to chord
distances.

For a lower estimate choose an interior zero of the harmonic extension
of \(U\) as \(a\), which exists by boundary degree. Then \(F=ze^{-iq}\)
has zero mean by the mean-value property and we rotate to \(F_1\ge0\).
Uniformly as \(H\to0\), \[
E(q)=O(H),\qquad |q_1|=O(H),\qquad H=Q(q)+O(H^{4/3}). \tag{Near.8}
\] Indeed Parseval yields \(\sum_{|k|\ge2}(|k|-1)|F_k|^2=2H\),
\(|F_{-1}|^2\le H\), hence \(\|F-z\|_2^2+\mathcal D(F-z)=O(H)\).
Monotonicity gives \(-q'\le1\). Integrating \(|e^{-iq}-1|^2(-q')\)
forward from a maximum to a minimum bounds \(2d-4|\sin(d/2)|\) by
\(2\pi\|F-z\|_2^2\) for the oscillation \(d\). Thus a branch has
\(\|q\|_\infty=O(H^{1/3})\) and \(\|q\|_2^2=O(H)\). The inverse phase is
Lipschitz there and shifting \(F-z\) by \(z^{-1}\) adds at most its
squared \(L^2\) norm to \(\mathcal D\). This proves \(E(q)=O(H)\). The
remainder \(e^{-it}-1+it\) has modulus at most \(t^2/2\) and Lipschitz
constant \(O(H^{1/3})\) on the range. Apply these bounds to \(F_0=0\)
and to the weighted norm in (Near.7) before squaring to get (Near.8).

\subsubsection{Projection and width}\label{B1-projection-and-width}

Let \(T=P_{a,N}\) be the symmetric truncation at this possibly complex
center. Put \(Y=(AT,BT)^T\), \(\gamma=G_{N,b}^{-1}Y\). Split
\(h=h_p+h_t+h_f\) where \[
h_p=-N^{-2}\sum_{k=1}^N\gamma^Tv_b(k/N)\sin(ku),\qquad
h_t'=-(P_a-T),\qquad (h_t)_0=0.
\] Then \(h_f'\) is band limited and \(A h_f'=B h_f'=0\). Consequently
\[E(h_p,h_f)=-\gamma^T(Ah_f',Bh_f')^T/(4N^2)=0.\] The tail is disjoint.
For \(y=C_a(h_p+h_t)\), \[
E(q,y)=E(y)=X=B_*+T_*,\qquad B_*=\frac{Y^TG_{N,b}^{-1}Y}{4N^2},\quad
T_*=\sum_{k>N}r^{2k}/k . \tag{Near.9}
\] This projection imposes no symmetry on the input.

Let \(k_0=\alpha/16\). Restrict to \(N^4H\le k_0(w^2+w)+1\). Larger
costs satisfy the lower bound directly. Then \(X\le E(q)=O(L^2/N^4)\),
\(|Y|\lesssim L/N\) and \(r=0\) is impossible. For \(p=-N\log r\),
keeping the first \(\lfloor N/L\rfloor\) terms yields
\(c_1L^{-1}e^{-2p(1+1/L)}\le T_*\le CL^2/N^4\). Thus
\(p\ge2L-\tfrac32\log L-O(1)\), \(1-r\gtrsim L/N\),
\(r^N\lesssim L^{3/2}/N^2\). The geometric remainder satisfies
\(|T-P_a|/P_a\le2r^{N+1}|1-\bar a z|/(1-r^2)=O(\sqrt L/N)\). Both pinned
Poisson values are at most \(CL/N\) by the average bound. Since
\(P_a\ge(1-r)/(1+r)\), one obtains \(p\asymp L\). Also \(|1-a|\) is
bounded below uniformly since \(|z-a|^2=(1-r^2)/P_a\) at the pins and
\(|z-1|\le1/(2N)\) there.

Thus on a fixed arc about zero, \(P_a\) and its first two derivatives
are \(O(L/N)\), while \(N^{-j}|(T-P_a)^{(j)}|\lesssim r^{N+1}\) for
\(j\le2\). The integral in (Near.3) gives \[
AT\ge\tanh(p/(2N))-Cr^{N+1},\qquad |BT|\lesssim L/N^3+r^{N+1},\qquad
N^4B_*\ge k_0p^2-O(L^{5/2}/N+L^4/N^2). \tag{Near.10}
\] Here the inverse matrix error is \(O(N^{-1})\) and
\(|Y|\lesssim L/N\). No term in (Near.10) is amplified by dividing by
the pin distance.

\paragraph{Uniform sideband error and
matching}\label{B1-uniform-sideband-error-and-matching}

Set \(y_p=C_a h_p\) and \(y_t=C_a h_t\). The boundary change of variable
gives \(2J(C_a f)\le\int f^2P_a\,d\mu\) for real \(f\). On the separated
arc \(P_a\lesssim L/N\) and \(\|h_p\|_2^2\lesssim|\gamma|^2/N^3\).
Elsewhere summation by parts gives \(|h_p|\lesssim |\gamma|/N^2\) by
uniform variation. Since \(\|h_t\|_2^2\le2T_* /(N+1)\) and
\(\|P_a\|_\infty\lesssim N/L\), \[
N^4 J(y_p)=O(L^3/N^2),\qquad J(y_t)\lesssim T_*/L .
\] Completing the square against \(y\) for \(k\ge2\) yields \[
Q(q)\ge X-2\Re(q_1\bar y_1)-J(y)+2|y_1|^2
-\sum_{k\ge2}\frac{|y_k|^2}{k-1}. \tag{Near.11}
\] Indeed \(k^2/(k-1)=k+1+1/(k-1)\) and (Near.9) fixes the pairing. The
exceptional first pairing is \(O(H^{3/2})\) by (Near.8).

Put \(G(p)=N^4e^{-2p}/(2p)\), distinct from the Gram matrix. As a right
Riemann sum for \(e^{-2px}/x\) on \([1,\infty)\), \(T_*\) differs from
the integral by at most \(e^{-2p}/N\). Two integrations by parts give \[
N^4 T_*=G(p)(1-1/(2p)+O(p^{-2}+p/N)).
\] First bound the last sum of (Near.11) by \(J(y)\). Equations
(Near.8)--(Near.11) give \(N^4 H\ge f(p)-o(1)\) for
\(f(p)=k_0p^2+(1-C/L)G(p)\). Since \(G(w)=k_0 w\), one has
\(f(w)=k_0(w^2+w)+O(1)\), \(f'(w)=O(1)\) and \(f''\ge2k_0\) eventually.
The supporting quadratic and the cost restriction imply \(|p-w|\le C_0\)
uniformly. On this interval \(G(p)\asymp L\).

For the sharper estimate, the analytic half of \(h_t\) is
\(F_t(z)=-i\sum_{k>N}\bar a^k z^k/k\). Its composition with \(B_a^{-1}\)
has constant \(F_t(a)=-iT_*\). Parseval and Poisson integration of
\(z^k\bar z^j\) give \[
J(y_t)=\sum_{k,j>N}\frac{r^{2\max(k,j)}}{kj}-T_*^2.
\] Group by \(\max(k,j)=N+l\). Replacing \(1/(kj)\) by \(1/N^2\) costs
at most \(2l/N\) relative to the replacement. With \(v=e^{-2p/N}\) the
sum of \((2l-1)v^l\) over \(l\ge1\) is \(v(1+v)/(1-v)^2\) and the
weighted mean of \(l\) is \(O((1-v)^{-1})\). This proves
\(N^4J(y_t)=G(p)/p+O(1/L)\).

For \(|\zeta|\le1/2\),
\(|B_a^{-1}(\zeta)|\le(r+1/2)/(1+r/2)\le1-(1-r)/3\). Hence
\(|F_t(B_a^{-1}(\zeta))|\le C e^{-p-p/6}/p\) by the geometric majorant
and \(1-r\ge p/(2N)\). For \(m=\lfloor p/20\rfloor\)
Cauchy\textquotesingle s estimate bounds \(N^4\sum_{k=1}^m |(y_t)_k|^2\)
by \(CN^4 4^m e^{-2p-p/3}/p^2\), exponentially small in \(p\). Above
\(m\) use \(1/(k-1)\le1/m\). Including the band by Cauchy--Schwarz gives
\[
N^4J(y)=G(p)/p+O(1/L),\qquad
N^4\sum_{k\ge2}|y_k|^2/(k-1)=O(1/L).
\] Inserting these estimates into (Near.11), with \(N^4H^{4/3}=o(1/L)\),
gives \[
N^4 H\ge \Phi(p)-O(1/L),\qquad
\Phi(p)=k_0 p^2+G(p)(1-3/(2p)).
\] Since \(G'=-(2+1/p)G\), \(\Phi'(w)=O(1)\) and \(\Phi''\asymp L\) on
\(|p-w|\le C_0\). The lower supporting quadratic gives
\(\Phi(p)\ge\Phi(w)-O(1/L)\).

For the actual finite pulse (Near.4) use \(a=-r\) without requiring a
harmonic zero. Then \(q=y\) up to a constant,
\(N^4 B_*=k_0 p^2+O(L^2/N+L^4/N^2)\) by the exact finite construction and uniform estimates, and direct summation
yields \[
\|q\|_\infty\lesssim A_0/N+r^{N+1}/((N+1)(1-r))=O(L/N^2).
\] Comparing the weighted norms in (Near.7) with the linear term and
then squaring gives \(|H-Q(q)|\lesssim\|q\|_\infty E(q)=O(L^3/N^6)\).
All estimates for the forced tail apply directly. Thus \[
N^4H=\Phi(p)+O(1/L)=\Phi(w)+O(1/L)=k_0(w^2+w-3/2)+O(1/L)
\] for both trial widths, since \(|p-w|\le1/L\). This proves (Near.2)
for the true exponential. No clipping, extra voltage tail or sideband
truncation enters (Near.4).

Finally \(w=2L-\log L+\tfrac12\log(2/\alpha)+O(\log L/L)\) uniformly.
More explicitly, the relative factor in (Near.1) is \[
1-\frac{\log L}{L}+\frac{1+\log(2/\alpha)}{2L}
+O\left(\frac{(\log L)^2}{L^2}\right).
\] In particular the uncorrected relative leading error has sharp order
\(\log L/L\) uniformly. The point \(b=0\) was used to extend the
normalized profile and quotient continuously. An actual single voltage
value imposed twice has no divided slope constraint. No finite-\(N\)
existence or uniqueness inference is made.

\section*{AI usage declaration}
This work was developed under the author's direction with extensive assistance from generative AI in mathematical research and manuscript preparation. The AI assistant contributed to the mathematical arguments and drafted most of the manuscript.

\section*{Data and code availability}
No external dataset is required. The supplementary archive includes the integer certificate for the compact outer-bound rectangle, with independent recalculation. The remaining estimates are analytic.


\begin{thebibliography}{9}
\bibitem{KKL} J. Keeling, I. Klich, and L. S. Levitov, Minimal excitation states of electrons in one-dimensional wires, \emph{Phys. Rev. Lett.} \textbf{97}, 116403 (2006), \href{https://doi.org/10.1103/PhysRevLett.97.116403}{doi:10.1103/PhysRevLett.97.116403}.
\bibitem{Dubois} J. Dubois et al., Minimal-excitation states for electron quantum optics using levitons, \emph{Nature} \textbf{502}, 659--663 (2013), \href{https://doi.org/10.1038/nature12713}{doi:10.1038/nature12713}.
\bibitem{Hofer} P. P. Hofer and C. Flindt, Mach--Zehnder interferometry with periodic voltage pulses, \href{https://arxiv.org/abs/1410.0574}{arXiv:1410.0574}.
\bibitem{DSW} B. Deng, L. Sun and J. Wei, Non-degeneracy and quantitative stability of half-harmonic maps from $\mathbb R$ to $\mathbb S$, \href{https://arxiv.org/abs/2107.08521}{arXiv:2107.08521}.
\bibitem{calibrated} L. Tao, The sharp finite-bandwidth hole cost of a calibrated leviton, Hexagon \href{https://hexagonmath.org/2612.05782v1}{2612.05782v1} (2026).
\end{thebibliography}
\end{document}